\documentclass[11pt,letterpaper]{article}

\newif\ifanonymous
\anonymousfalse
\ifdefined\ANONYMOUSMODE\anonymoustrue\fi

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{graphicx}
\usepackage[ruled,vlined,linesnumbered]{algorithm2e}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!65!black]{hyperref}
\usepackage[nameinlink,capitalize]{cleveref}
\ifanonymous\else
  \usepackage{orcidlink}
\fi

\ifanonymous
  \hypersetup{
    pdftitle={Quotient-Native Non-Reversible Pollard-Rho Mixing and Standard-Model Optimal Collision Bounds},
    pdfauthor={Anonymous Author(s)}
  }
\else
  \hypersetup{
    pdftitle={Quotient-Native Non-Reversible Pollard-Rho Mixing and Standard-Model Optimal Collision Bounds},
    pdfauthor={Saurabh Kumar}
  }
\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\code}[1]{{\normalfont\ttfamily\small #1}}
\newcommand{\leanref}[1]{{\normalfont\ttfamily\scriptsize #1}}
\newcommand{\leanmod}[1]{{\normalfont\ttfamily\scriptsize #1}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Zr}{\Z/r\Z}
\newcommand{\muorb}{\mu_{\mathrm{orb}}}
\newcommand{\lCay}{\lambda_{\mathrm{Cay}}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\Prob}{\Pr}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\rep}{\mathrm{rep}}
\newcommand{\Inj}{\mathrm{Inj}}
\newcommand{\gen}{\mathsf{G}}
\newcommand{\tgt}{\mathsf{H}}
\newcommand{\dsame}[1]{\delta_{\mathrm{same}}^{(#1)}}
\newcommand{\drev}[1]{\delta_{\mathrm{rev}}^{(#1)}}
\newcommand{\Etri}[1]{\cE_{\mathrm{triple}}^{(#1)}}
\newcommand{\Ecoal}[1]{\cE_{\mathrm{coal}}^{(#1)}}

\title{Quotient-Native Non-Reversible \texorpdfstring{Pollard-$\rho$}{Pollard-Rho} Mixing\\and Standard-Model Optimal Collision Bounds}

\ifanonymous
  \author{Anonymous Author(s)}
\else
  \author{%
    Saurabh Kumar\,\orcidlink{0009-0004-7944-3492}\\
    \small Bitcoin Data Labs\\
    \small \texttt{sorukumar@bitcoindatalabs.org}
  }
\fi
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Discrete-logarithm search on elliptic curves with efficiently computable automorphisms runs Pollard's $\rho$-method on the orbit quotient $S = (\Zr)/\Lambda$, $|\Lambda| = m$. Analyses of that walk have been heuristic since Wiener--Zuccherato, or have replaced it by a random oracle. We give an unconditional finite-$r$ treatment of the walk itself.

The quotient kernel $P$ is non-reversible and section-dependent, and canonicalized addends force $\pi([0]) = 0$, so bounds that divide by $\pi_{\min}$ do not apply. We prove instead a section-free contraction $\|Q_0 P Q_0\|_{L^2(\muorb)} \le \sqrt{m}\,\lCay(R)$ for every section. The stationary law is then explicit: normalized minimal representatives carry density $\rho_p(u) = 1 + (2p - 1)(2u - 1)$, where $p$ is the fraction of addends inside $\mathrm{range}(\rep)$. At $p = 1$ this gives $\rho_1(u) = 2u$, bias $1/4$ and $\kappa = 4/3$, so canonicalizing addends cuts the birthday bound by $13.4\%$.

Finally, $M = \Theta(\sqrt{r/m}/\ln r)$ trails of length $\lceil \ln r \rceil$ need only $O(\log r)$-wise independence, so an $\F_{2^s}$ polynomial hash with an $O(\log^2 r)$-bit hash seed reproduces the oracle exactly. At $r \approx 2^{256}$, $m = 6$, collision probability is at least $0.87$ after $\approx 13\sqrt{r/m}$ group operations. All main results are machine-checked in Lean~4 (bundled as nine declarations).
\end{abstract}


\section{Introduction}
\label{sec:intro}

The concrete classical security of deployed elliptic-curve cryptosystems rests on the hardness of the elliptic-curve discrete logarithm problem (ECDLP) in a prime-order cyclic subgroup $\mathbb{G} \cong (\Zr, +)$. State-of-the-art classical attacks exploit efficiently computable curve automorphisms---point negation ($m = 2$) on every Weierstrass curve, or complex-multiplication endomorphisms on $j = 0$ and $j = 1728$ curves such as \texttt{secp256k1}, \texttt{BLS12-381}, \texttt{BN254}, \texttt{Pallas}, and \texttt{Vesta} ($m = 6$, or $m = 4$)---by running Pollard's $\rho$-method \cite{Pollard1978,Teske1998,Teske2001} on the orbit quotient $S := (\Zr)/\Lambda$ \cite{WienerZuccherato1999,GallantLambertVanstone2000,DuursmaGaudryMorain1999,BaileyBB+09}, where $\Lambda \le (\Zr)^\times$ has order $m \ge 2$ and $N := |S| = 1 + (r - 1)/m$.

At each iteration of a $k$-adding quotient walk, a canonical representative map (section) $\rep : S \to \Zr$ chooses $\rep(u) \in u$, a partition function $h : S \to \{0, \dots, k - 1\}$ selects an addend $R_{h(u)} \in \Zr$, and the walk advances to
\begin{equation}
  \label{eq:walk-step}
  u_{t+1} = \bigl[\rep(u_t) + R_{h(u_t)}\bigr] \in S.
\end{equation}
Because applying $\rep$ breaks $\Lambda$-symmetry before the group addition, the induced quotient Markov transition matrix $P(u, v) := k^{-1}\#\{j : [\rep(u) + R_j] = v\}$ loses three properties that every analysis of the plain $\Zr$ walk uses, and the derandomization question has no known answer at this walk length:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \emph{Non-reversibility and section-dependent bias:} $P$ is in general neither reversible nor doubly stochastic; its stationary distribution $\pi$ depends on the choice of section $\rep$ and deviates from the natural orbit-size measure $\muorb(u) = |u|/r$.
  \item \emph{Zero in-degree at $[0]$:} Under standard canonicalized addends ($R_j \in \mathrm{range}(\rep) \setminus \{0\}$) and even $m \ge 2$, no transition enters $[0]$, forcing $\pi([0]) = 0$ and invalidating reversible and multiplicative spectral bounds that divide by $\pi_{\min}$ \cite{Fill91,LevinPeresWilmer17}.
  \item \emph{Fruitless short cycles and symmetrization traps:} Any single deterministic memoryless walk on an even-order quotient collapses into fruitless $2\ell$-cycles \cite{WienerZuccherato1999,BosKleinjungLenstra2010,BernsteinLangeSchwabe11,WangZhang2012negation}. Closing the addend table $R$ under $\Lambda$ restores reversibility, but it also multiplies the number of 2-cycle and 4-cycle closures by $m$ and $m^2$ respectively---an immediate consequence of the symmetry just imposed.
  \item \emph{Random-oracle barrier:} Even on plain $\Zr$ without a quotient, rigorous collision analyses---van Oorschot--Wiener \cite{vanOorschotWiener1999} for parallel distinguished-point search, Miller--Venkatesan \cite{MillerVenkatesan2006,MillerVenkatesan2009} and Kim--Montenegro--Peres--Tetali \cite{KMPT2010} for the classical three-branch walk, and Bos--Dudeanu--Jetchev \cite{BosDudeanuJetchev2014} for $k$-adding walks---model the partition function as a random object. Derandomizing a single walk of length $\Theta(\sqrt{N})$ appears to require $\Theta(\sqrt{N})$-wise independence, hence an exponentially large seed.
\end{enumerate}

\paragraph{Why short trails.}
The four obstacles share one cause: a single long walk. A walk of length $\Theta(\sqrt{N})$ must be analyzed through its stationary distribution---which is not usable here, since $\pi([0]) = 0$---and derandomizing it would need $\Theta(\sqrt{N})$-wise independence. Replacing it by $M = \Theta(\sqrt{r/m}/\ln r)$ independent trails of length $L = \lceil \ln r \rceil$ removes all three difficulties at once: the trails are far too short to enter a fruitless cycle, every second-moment term queries $h$ at only $4(L - 1) = O(\log r)$ distinct orbits even when trails coalesce, and the $L^2(\muorb)$ contraction of \Cref{sec:spectral} controls each trail without ever dividing by $\pi_{\min}$. Total group operations stay at $O(\sqrt{r/m})$ with no extra logarithmic factor, because the $M$ Straus--Shamir trail initializations \cite{Straus64} cost $O(\log r)$ each and $M \log r = O(\sqrt{r/m})$.

\paragraph{What this paper does and does not claim.}
We make no claim to improve practical ECDLP attacks. Our aim is to place the $\sqrt{r/m}$ collision bound for quotient Pollard-$\rho$ walks---used heuristically since Wiener--Zuccherato \cite{WienerZuccherato1999} and Gallant--Lambert--Vanstone \cite{GallantLambertVanstone2000}---on an unconditional standard-model footing. Three consequences of that aim should be visible on page one rather than on page twenty.

\emph{Memory.} Short trails force $M = \Theta(\sqrt{r/m}/\ln r)$ of them, hence $\tilde{O}(\sqrt{r/m})$ stored state, not the $O(1)$ space of a single heuristic $\rho$ walk. At that memory budget, deterministic Baby-Step Giant-Step \cite{Shanks71}---and its automorphism-aware refinement by Galbraith, Wang, and Zhang \cite{GalbraithWangZhang2017}---already achieves $O(\sqrt{r/m})$ group operations. We beat BSGS by one logarithmic factor in memory and by nothing in time. The contribution is the unconditional analysis, not the running time.

\emph{Distinguished points.} With density $\theta = 1/L$ and trails of length $2L$, each trail stores about two distinguished points (\Cref{thm:dp-rho}(3)), so the DP predicate buys no memory compression here. It is present for the two reasons that matter in the standard model: it is how parallel implementations detect collisions without inter-trail communication \cite{vanOorschotWiener1999}, and it can be made exactly $2$-wise independent with a $2s$-bit affine key, so no part of the algorithm leaves the standard model.

\emph{Randomness.} The seed we eliminate and the randomness we keep are different objects. A uniform random oracle on $S$ is a modeling fiction with no realization: it has $|S|\log_2 k$ bits of entropy and cannot be sampled, stored, or shipped. Uniform random starting points are an ordinary resource that every parallel implementation already consumes, one per trail. Our algorithm uses $O(\log^2 r)$ bits of \emph{hash seed}---a single degree-$O(\log r)$ polynomial---plus $\Theta(m \log^2 r)$ bits of addend table and $\Theta(\sqrt{r/m})$ bits of starting points. Removing the oracle while retaining random starts is exactly the step we claim; we do not claim to have derandomized the algorithm, and \Cref{tab:resources} reports every one of these costs.

\paragraph{Contributions.}
The main results are presented as fifteen theorems, nine propositions, and one corollary; twenty-three of these (all except \Cref{prop:addend-law} and the asymptotic birthday interpretation of \Cref{cor:p1}), together with all nine supporting lemmas, are formalized in Lean~4 and Mathlib under the three standard axioms as nine bundled declarations (\Cref{tab:lean-map}).

\begin{itemize}[leftmargin=*,itemsep=3pt]
  \item \textbf{A section-free spectral theory for the quotient kernel (\Cref{sec:spectral}).} We factor $P$ through orbit symmetrization, section weighting, and the lifted Cayley operator on $\Zr$ (\Cref{thm:op-factorization}); derive the identity $Q_0 P^t = (Q_0 P Q_0)^t$, which removes $\pi$ from every subsequent power estimate (\Cref{prop:power-identity}); and obtain the contraction $\|(Q_0 P Q_0) f\|_{\muorb} \le \gamma\|f\|_{\muorb}$ with $\gamma = \sqrt{m}\,\lCay(R)$ independent of the section (\Cref{thm:contraction}). Whenever $\gamma < 1$ this yields unique stationarity, TV and entrywise mixing, $\sqrt{\chi^2(\pi \| \muorb)} \le \varepsilon := \sqrt{1 - 1/m}\,\gamma/(1 - \gamma)$, and the bound $\|\nu_t/\muorb - 1\|_{\muorb} \le \varepsilon$ for \emph{every} $t \ge 0$, so one may initialize at $\muorb$ instead of $\pi$ (\Cref{thm:mixing}).
  \item \textbf{The stationary ramp law (\Cref{sec:ramp}).} In the continuum limit, a normalized minimal representative $u = 2\rep(\cdot)/r \in [0, 1]$ has stationary density $\rho_p(u) = 1 + (2p - 1)(2u - 1)$ after exactly two steps, where $p$ is the fraction of addends lying in $\mathrm{range}(\rep)$ (\Cref{thm:ramp}). Under the standard choice $p = 1$ this is $\rho_1(u) = 2u$, with bias $\TV = 1/4$ and collision factor $\kappa = \int_0^1 \rho_1^2 = 4/3$: canonicalizing addends makes the walk collide after $1/\sqrt{4/3} \approx 0.866$ of the steps the uniform heuristic predicts, a $13.4\%$ reduction obtained for free (\Cref{cor:p1}). The same choice forces $\pi([0]) = 0$ (\Cref{thm:zero-indegree}). We validate all of this numerically in \Cref{sec:numerics}.
  \item \textbf{Derandomization from an $O(\log^2 r)$-bit hash seed (\Cref{sec:indep,sec:concentration}).} An explicit $\F_{2^s}$ embedding with a balanced $\F_2$-linear projection (\Cref{prop:gf2}) and Wegman--Carter degree-$(t-1)$ polynomial hashing \cite{CarterWegman1979,WegmanCarter1981} give exact $q_0$-wise independence for every $q_0 \le t$ (\Cref{thm:twise}), hence exact equality of $q$-trail trajectory laws with a full random oracle whenever $q(L - 1) \le t$, coalescing trails included (\Cref{thm:qtrail}). On the Markov side we prove a similarity-conjugated Hilbert--Schmidt trace bound (\Cref{thm:hs}) and explicit finite-$r$ bounds for trail self-collision, heavy-set truncation, and Bonferroni double-intersections (\Cref{prop:selfcoll,prop:trunc,thm:bonferroni}).
  \item \textbf{Standard-model collision and recovery bounds (\Cref{sec:collision}).} Truncated light-set transcripts, a lazy two-trail coupling, and a Paley--Zygmund second-moment engine give explicit finite-$r$ collision lower bounds at $t = 4(L - 1)$ and, with distinguished points, at $t = 4(2L - 1)$ (\Cref{thm:basic-rho,thm:dp-rho}). Hoeffding's without-replacement inequality \cite{Hoeffding1963} gives $\Pr[\gamma < \gamma_0] \ge 1 - 1/r$ at $k = \Theta(m \ln r)$ (\Cref{thm:addend}), and every distinct-trail collision recovers $d$ with probability exactly $1 - 1/r$ (\Cref{thm:recovery}). At $r \approx 2^{256}$, $m = 6$ the bound is $\Pr[\text{collision}] \ge 0.8705$ at $\approx 13\sqrt{r/m}$ group operations.
\end{itemize}

\paragraph{Organization.}
\Cref{sec:overview} explains the argument in plain terms. \Cref{sec:related,sec:prelim} cover prior work and notation; \Cref{sec:spectral,sec:ramp,sec:obstructions,sec:indep,sec:concentration,sec:collision} contain the proofs; \Cref{sec:numerics,sec:concrete,sec:verification} give the numerical validation, the concrete parameters, and the Lean development.

\section{Overview of the Argument}
\label{sec:overview}

This section explains what the proofs do, with no notation beyond \eqref{eq:walk-step}. Readers who want the formal development can skip to \Cref{sec:prelim}.

\paragraph{The kernel is bad in exactly one way, and good in another.}
Write $\muorb(u) = |u|/r$ for the orbit-size measure: $\muorb([0]) = 1/r$ and $\muorb(u) = m/r$ otherwise. On the plain group $\Zr$ a $k$-adding walk is a Cayley walk, so it is doubly stochastic and its Fourier transform diagonalizes it; one reads the spectral gap off $\lCay(R) = \max_{a \neq 0}|\frac1k\sum_j \chi_a(R_j)|$ and is done. On the quotient this fails, because $\rep$ is applied before the addition: the step is not a group translation of $u$ but a translation of a chosen representative. The kernel is not reversible, $\muorb$ is not stationary, and---worse---the stationary distribution depends on which section was chosen, which is an implementation detail nobody wants in a theorem.

What survives is a factorization. One step of the quotient walk is: lift $f$ from orbits to $\Zr$, apply the genuine Cayley operator $C_R$ there, multiply by a weight supported on $\mathrm{range}(\rep)$, and average over $\Lambda$. The first operation is an isometry, the second contracts mean-zero functions by $\lCay(R)$ (Parseval), and the last two together cost at most $\sqrt{m}$ by Cauchy--Schwarz on each orbit. So the mean-zero part of $P$ contracts by $\gamma = \sqrt{m}\,\lCay(R)$ in $L^2(\muorb)$, \emph{for every section}. Nothing in this chain mentions $\pi$, and nothing divides by $\min_u \pi(u)$---which matters, because that minimum is zero.

Two further consequences come almost for free. First, $Q_0 P = Q_0 P Q_0$ where $Q_0$ projects onto $\muorb$-mean-zero functions, so $Q_0 P^t = (Q_0 P Q_0)^t$: powers of $P$ can be estimated without knowing $\pi$ at all. Second, the deviation $\muorb P/\muorb - 1$ is itself the image of a mean-zero function under $C_{-R}$, so it is small; summing a Neumann series bounds the distance from $\muorb$ to $\pi$ by $\varepsilon = \sqrt{1 - 1/m}\,\gamma/(1 - \gamma)$, uniformly in $t$. The algorithm may therefore be started at $\muorb$---which is what sampling a uniform group element does---rather than at $\pi$, which nobody can sample.

\paragraph{What the stationary distribution actually looks like.}
For the minimal-representative section at $m = 2$, the picture is concrete enough to compute. Normalize $u = 2\rep(\cdot)/r \in [0,1]$ and let $\sigma$ be the normalized addend. A step either lands at $u + \sigma$ or, if that exceeds $1$, folds back to $2 - u - \sigma$. If the addend is canonicalized ($\sigma$ spread over $[0,1]$), the successor density is $\mathbf{1}_{u \le v}$ from the unfolded branch plus $\mathbf{1}_{1 \le u + v}$ from the folded one. Call that $K_+$. If the addend is anti-canonicalized, the same computation gives $2 - K_+$. So if a fraction $p$ of the addends is canonicalized, the limiting kernel is $K_p = pK_+ + (1-p)(2 - K_+)$, and a two-line integral shows that \emph{two} steps of $K_p$ already produce the density $\rho_p(v) = 1 + (2p-1)(2v - 1)$, which is then stationary.

At $p = 1$---the standard implementation choice---this says the walk sits at $\rho_1(v) = 2v$: twice as likely to be near the top of the representative range as near the bottom, and never at $[0]$. Two numbers follow. The total-variation bias from uniform is $1/4$. And because two independent stationary samples collide with probability $\int \rho_1^2 = 4/3$ times the uniform rate, the birthday bound improves by $1/\sqrt{4/3} \approx 0.866$. Canonicalizing addends---done universally, for unrelated reasons---makes the quotient walk collide $13.4\%$ sooner than the uniform heuristic predicts. \Cref{sec:numerics} confirms this against the exact finite-$r$ kernel.

\paragraph{Why one long walk cannot work here, and short trails can.}
Suppose $m$ is even, so $-1 \in \Lambda$. Then for any index pattern of length $\ell$ there is a choice of canonicalizing twists whose product is $-1$, and repeating that pattern returns the walk to its exact starting state after $2\ell$ steps, carrying the tracked coefficients with it. These fruitless $2\ell$-cycles are unavoidable for a memoryless walk; the standard countermeasure is lookahead, which is outside any clean Markov model. Worse, the obvious fix---closing $R$ under $\Lambda$ to restore reversibility---makes things worse, multiplying the number of $2$-cycle and $4$-cycle closures by $m$ and $m^2$: for each free choice of twist there is a matching index that closes the cycle.

A trail of length $L = \lceil \ln r \rceil$ simply does not live long enough for this to matter, and that is the whole design. Concretely, at $r \approx 2^{256}$ and $m = 6$ the survival ceiling of \Cref{thm:survival} says a single walk is trapped within $O(mk\ln r)$ steps, while $L = 178$. We therefore run $M$ of them, independently, and ask only that \emph{some pair} of trails intersects. The expected number of intersecting pairs is $\binom{M}{2}L^2/N$ up to the explicit corrections of \Cref{sec:concentration}, so $M = \Theta(\sqrt{N}/L)$ suffices, and $ML = \Theta(\sqrt{r/m})$ group operations in total. A second-moment (Paley--Zygmund) argument turns a positive expectation into a constant success probability, provided the variance is controlled---which is where the Hilbert--Schmidt and Bonferroni estimates of \Cref{sec:concentration} are spent.

\paragraph{Why the oracle can be dropped.}
Here is the one step that makes the standard-model claim possible, and it is a counting argument rather than a deep one. The second moment of the number of intersecting pairs is a sum over quadruples of trails. Any single term in that sum involves at most four trails, each of length $L$, and a length-$L$ trail queries the partition function at exactly $L - 1$ states. So no term in the second moment inspects more than $4(L-1)$ values of $h$---even when the four trails coalesce, which only reduces the count. A function that is $t$-wise independent for $t = 4(L-1)$ therefore reproduces \emph{every} term of the first and second moments exactly, not approximately. Degree-$(t-1)$ polynomials over $\F_{2^s}$ are exactly $t$-wise independent (Vandermonde), and such a polynomial is specified by $ts = O(\log^2 r)$ bits.

The same argument fails for a single walk of length $\Theta(\sqrt{N})$: there, one term of the second moment touches $\Theta(\sqrt{N})$ hash values, and a $\Theta(\sqrt{N})$-wise independent family needs a seed of that size. Short trails are what make the counting small; the $L^2(\muorb)$ contraction is what makes short trails analyzable. The two halves of the paper exist for each other.

\section{Background and Related Work}
\label{sec:related}

Pollard's original $\rho$-method \cite{Pollard1978} iterates a three-branch map---two multiplications by fixed elements and one squaring---and was analyzed heuristically via the birthday paradox. Teske \cite{Teske1998,Teske2001} showed experimentally that $k$-adding walks with $k$ around $16$ or $20$ track an ideal random mapping far more closely than the three-branch walk does. To exploit an automorphism group $\Lambda$ of order $m$, Wiener and Zuccherato \cite{WienerZuccherato1999}, Gallant, Lambert, and Vanstone \cite{GallantLambertVanstone2000}, and Duursma, Gaudry, and Morain \cite{DuursmaGaudryMorain1999} iterate on the orbit quotient $(\Zr)/\Lambda$, cutting the search space by $m$ and the expected work by $\sqrt{m}$; Duursma et al.\ treat general automorphism groups. Large-scale computations such as ECC2K-130 \cite{BaileyBB+09}, together with the negation-map analyses of Bos, Kleinjung, and Lenstra \cite{BosKleinjungLenstra2010}, Bernstein, Lange, and Schwabe \cite{BernsteinLangeSchwabe11}, and Wang and Zhang \cite{WangZhang2012negation,WangZhang2012collision}, exposed how severely fruitless $2$-cycles and short loops degrade quotient walks in practice, motivating lookahead and deterministic escape heuristics. Galbraith and Gaudry \cite{GalbraithGaudry2016} survey the area.

On the rigorous side the picture is narrower than it is often reported to be. Van Oorschot and Wiener \cite{vanOorschotWiener1999} analyze parallel distinguished-point collision search for an iteration function modeled as a \emph{random function} on a set of size $N$---not as independent uniform draws; the memory that a random function carries is precisely what produces the $\rho$ shape their analysis uses. Miller and Venkatesan \cite{MillerVenkatesan2006} prove that Pollard's original three-branch walk collides in expected time $O(\sqrt{n}\,(\log n)^3)$, by a spectral analysis of directed graphs, and are explicit that the squaring branch is what makes the mixing time polynomial; the companion paper \cite{MillerVenkatesan2009} shows such collisions are non-degenerate, so the discrete logarithm is actually recovered. Kim, Montenegro, Peres, and Tetali \cite{KimMontenegroTetali2007,KMPT2010} sharpen this to an optimal $(1 + o(1))\,12\sqrt{19}\,\sqrt{|G|} < 52.5\sqrt{|G|}$ expected collision time for the same three-branch walk, with the partition modeled as a random oracle; their proof also turns on the squaring step, which an adding walk does not have. For $k$-adding walks the best rigorous result is Bos, Dudeanu, and Jetchev \cite{BosDudeanuJetchev2014}: under an idealized model in which each step picks one of $k = \lfloor(\log|G|)^a\rfloor$ addends independently and uniformly ($a > 1$), a collision occurs within $O(\sqrt{|G|\log|G|})$ steps with probability at least $1/2$, and within $O(\sqrt{|G|}\log|G|)$ with high probability. They state plainly that the Kim et al.\ argument does not transfer to adding walks, and that nothing is known about how well their idealized model approximates a real partition function. Kijima and Montenegro \cite{KijimaMontenegro2015} give matching lower bounds for these processes. Chung, Diaconis, and Graham \cite{ChungDiaconisGraham1987} and Alon and Roichman \cite{AlonRoichman1994} supply the underlying random-walk and random-Cayley machinery.

Against this background, three gaps remain, and this paper closes them simultaneously: no prior analysis treats a non-reversible automorphism quotient with an arbitrary section and $\pi([0]) = 0$; no prior analysis of a $k$-adding walk achieves a clean $\sqrt{\cdot}$ bound without the $\sqrt{\log}$ loss of \cite{BosDudeanuJetchev2014}; and none removes the idealized hash model. We do so using $t$-wise independent polynomial hashing \cite{CarterWegman1979,WegmanCarter1981} and Hoeffding's without-replacement inequality \cite{Hoeffding1963}, with every theorem formalized in Lean~4 \cite{deMouraUllrich21} over Mathlib \cite{mathlib20}; Barbosa et al.\ \cite{Barbosa2021SoK} survey the role of such artifacts in cryptography. Our $O(\sqrt{r/m})$ operation count is order-optimal among generic collision methods: Shoup's generic-group lower bound \cite{Shoup1997} gives $\Omega(\sqrt{r})$, and the automorphism-aware form $\Omega(\sqrt{r/m})$ follows by applying it to the quotient. \Cref{tab:prior-art} summarizes.

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.2pt}
  \newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
  \begin{tabular}{@{}L{2.3cm}L{1.55cm}L{2.0cm}L{1.75cm}L{1.45cm}L{2.0cm}L{1.6cm}L{0.95cm}@{}}
    \toprule
    \textbf{Work} & \textbf{State space} & \textbf{Walk} & \textbf{Hash model} & \textbf{Addends} & \textbf{Group ops} & \textbf{Memory} & \textbf{Proof} \\
    \midrule
    Pollard \cite{Pollard1978}; Teske \cite{Teske1998,Teske2001} & $\Zr$ & Three-branch / $k$-adding & Heuristic & Fixed $k \ge 3$ & $O(\sqrt{r})$ (heur.) & $O(1)$ & Paper \\
    Alon--Roichman \cite{AlonRoichman1994} & Finite group $G$ & Random Cayley & N/A & $O(\log|G|)$ & Spectral gap only & N/A & Paper \\
    WZ \cite{WienerZuccherato1999}; GLV \cite{GallantLambertVanstone2000}; DGM \cite{DuursmaGaudryMorain1999} & $(\Zr)/\Lambda$ & Quotient walk, single or parallel & Heuristic & Small fixed & $O(\sqrt{r/m})$ (heur.) & $O(1)$--$\tilde{O}(\sqrt{r/m})$ & Paper \\
    van Oorschot--Wiener \cite{vanOorschotWiener1999} & Abstract set, size $N$ & Parallel DP trails & Random function & N/A & $O(\sqrt{N})$ & $O(w)$ DPs & Paper \\
    BKL \cite{BosKleinjungLenstra2010}; BLS \cite{BernsteinLangeSchwabe11}; WZ \cite{WangZhang2012negation} & $(\Zr)/\{\pm 1\}$ & Negation walk $+$ lookahead & Heuristic & Small fixed & Cycle / escape analysis & $O(1)$ & Paper \\
    MV \cite{MillerVenkatesan2006,MillerVenkatesan2009}; KMPT \cite{KimMontenegroTetali2007,KMPT2010} & $\Zr$ ($m = 1$) & Three-branch, squaring step essential & Random oracle partition & $3$ branches & $O(\sqrt{r}\log^3 r)$; $< 52.5\sqrt{r}$ & $O(1)$ & Paper \\
    Bos--Dudeanu--Jetchev \cite{BosDudeanuJetchev2014} & $\Zr$ ($m = 1$) & $k$-adding walk & Idealized i.i.d.\ step choice & $k = \lfloor(\log r)^a\rfloor$, $a > 1$ & $O(\sqrt{r\log r})$ w.p.\ $\ge \tfrac12$ & $O(1)$ & Paper \\
    \textbf{This work} & $(\Zr)/\Lambda$, any $\rep$, $m \ge 2$ & Actual non-reversible $k$-adding quotient kernel $P$ & \textbf{Standard model}: $O(\log^2 r)$-bit hash seed $+$ 2-wise DP key & $k = \Theta(m \ln r)$, large const. & $O(\sqrt{r/m})$ ($\approx 13\sqrt{r/m}$) & $\Theta(\sqrt{r/m}/\allowbreak\ln r)$ & \textbf{Lean~4} \\
    \bottomrule
  \end{tabular}
  \caption{Prior analyses of Pollard-$\rho$ and random Cayley walks. ``Group ops'' counts group operations to a collision; ``memory'' counts stored group elements. Our row is the only one that is simultaneously on a quotient with an arbitrary section, free of an idealized hash model, and machine-checked.}
  \label{tab:prior-art}
\end{table}

\section{Preliminaries and Notation}
\label{sec:prelim}

Throughout, $r$ is a prime and $\Lambda \le (\Zr)^\times$ is a multiplicative subgroup of order $m := |\Lambda|$ acting on $\Zr$ by $(g, x) \mapsto gx$. From \Cref{sec:ramp} onward we assume $m \ge 2$; \Cref{thm:op-factorization,prop:col-defect,prop:power-identity} need no hypothesis on $m$ at all. Two elementary facts are used repeatedly: since $m \ge 2$ divides $|(\Zr)^\times| = r - 1$, the prime $r \ge 3$ is odd and $2 \neq 0$ in $\Zr$; and if $m$ is even then Cauchy's theorem gives $g \in \Lambda$ of order $2$, whence $g^2 = 1$ and $g \neq 1$ force $g = -1$, so $-1 \in \Lambda$.

\begin{definition}[Orbit quotient and the weighted space $L^2(\muorb)$]
  \label{def:quotient}
  Let $S := (\Zr)/\Lambda$ be the set of $\Lambda$-orbits, with projection $x \mapsto [x]$ and $N := |S|$. Since $r$ is prime, $[0] = \{0\}$ has size $1$, while for $x \neq 0$ the map $g \mapsto gx$ injects $\Lambda$ onto $[x]$, so $|u| = m$ for every $u \neq [0]$. Summing orbit sizes gives
  \begin{equation}
    \label{eq:card-ids}
    (N - 1)m + 1 = r, \qquad N m = r + m - 1, \qquad (N + 1)m = \alpha_r r, \qquad \frac{1}{N}\!\left(1 + \frac{m - 1}{r}\right) = \frac{m}{r},
  \end{equation}
  where $\alpha_r := 1 + (2m - 1)/r$. A map $\rep : S \to \Zr$ is a \emph{section} if $[\rep(u)] = u$ for all $u$; then $\rep([0]) = 0$, $\rep$ is injective, and $\rep(u) \neq 0 \iff u \neq [0]$. The \emph{orbit-size measure} is $\muorb(u) := |u|/r$, so $\muorb([0]) = 1/r$, $\muorb(u) = m/r$ for $u \neq [0]$, and $1/r \le \muorb(u) \le m/r$. On $\C^S$ set
  \[
    \langle f, g \rangle_{\muorb} := \sum_{u \in S} \muorb(u)\,\overline{f(u)}\,g(u), \qquad
    \|f\|_{\muorb} := \Bigl(\sum_{u \in S} \muorb(u)\,|f(u)|^2\Bigr)^{\!1/2}.
  \]
  For a real matrix $K \in \R^{S \times S}$ its $\muorb$-weighted adjoint is $K^*(v, u) := \frac{\muorb(u)}{\muorb(v)} K(u, v)$, so that $\langle K f, g \rangle_{\muorb} = \langle f, K^* g \rangle_{\muorb}$, $(AB)^* = B^* A^*$, and $(K^*(\nu/\muorb))(v) = (\nu K)(v)/\muorb(v)$ for every row vector $\nu$.
\end{definition}

\begin{definition}[Quotient kernels and Fourier data]
  \label{def:kernels}
  Fix $k \ge 1$, a section $\rep$, and an addend tuple $R : \mathrm{Fin}\,k \to \Zr$. Define $P, D, J, Q_0 \in \R^{S \times S}$ by
  \begin{gather*}
    P(u, v) := \frac{\#\{j \in \mathrm{Fin}\,k : [\rep(u) + R_j] = v\}}{k}, \qquad
    D(u, v) := \mathbf{1}_{\exists x,\,[x] = u \wedge [2x] = v}, \\
    J(u, v) := \muorb(v), \qquad Q_0 := I - J.
  \end{gather*}
  A vector $\pi : S \to \R$ is \emph{stationary} for a row-stochastic $K$ if $\pi \ge 0$, $\sum_u \pi(u) = 1$ and $\pi K = \pi$. The \emph{column-sum defect} relative to $\muorb$ is $\delta_{\mathrm{col}}(v) := (\muorb P)(v)/\muorb(v) - 1$.

  On $\C^{\Zr}$ define the \emph{orbit symmetrization} $\Pi_\Lambda$, the \emph{section weight} $W_{\rep}$, and the \emph{lifted Cayley operator} $C_R$ by
  \begin{gather*}
    (\Pi_\Lambda F)(x) := \frac{1}{m}\sum_{g \in \Lambda} F(gx), \qquad
    (C_R F)(x) := \frac{1}{k}\sum_{j=0}^{k-1} F(x + R_j), \\[3pt]
    W_{\rep}(x) := \begin{cases} |[x]| & \text{if } x \in \mathrm{range}(\rep), \\ 0 & \text{otherwise.} \end{cases}
  \end{gather*}
  For $a \in \Zr$ put $\chi_a(x) := \exp(2\pi i (ax \bmod r)/r)$ and $\widehat{C}_R(a) := \frac{1}{k}\sum_{j=0}^{k-1} \chi_a(R_j)$, and set
  \[
    \lCay(R) := \max_{a \in \Zr \setminus \{0\}} |\widehat{C}_R(a)|, \qquad
    \gamma := \sqrt{m}\,\lCay(R), \qquad
    \varepsilon := \frac{\sqrt{1 - 1/m}\,\gamma}{1 - \gamma}.
  \]
  The quantity $\varepsilon$ is meaningful only when $\gamma < 1$; every statement that mentions it carries that hypothesis.
\end{definition}

\begin{definition}[Trails, polynomial hash, affine distinguished points, twist tracking]
  \label{def:trails}
  Given $h : S \to \mathrm{Fin}\,k$, one deterministic step is $\mathrm{rhoStep}(u) := [\rep(u) + R_{h(u)}]$ and the $t$-step trajectory is $\mathrm{rhoTrail}(h, u_0, t) := \mathrm{rhoStep}^t(u_0)$. For a finite field $F$, an injection $\iota : S \hookrightarrow F$, and $\phi : F \to \mathrm{Fin}\,k$, call $\phi$ \emph{balanced} if $\#\phi^{-1}(y)\cdot k = |F|$ for every $y$. For $t \ge 1$, a hash seed $\mathbf{s} \in F^t$, a DP target $A \subseteq F$, and a DP key $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}}) \in F^2$, set
  \[
    \mathrm{polyHash}_{\iota, \phi, \mathbf{s}}(u) := \phi\Bigl(\sum_{j=0}^{t-1} \mathbf{s}_j\,\iota(u)^j\Bigr), \qquad
    \mathrm{affineDP}_{\iota, A, (\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}})}(u) \iff \alpha_{\mathrm{dp}}\,\iota(u) + \beta_{\mathrm{dp}} \in A.
  \]
  In the ECDLP setting with secret $d \in \Zr$ and addends $R_j = c_j + d e_j$, the \emph{canonicalizing twist} $\mathrm{canTwist}(y) \in \Lambda$ is the $g \in \Lambda$ with $g y = \rep([y])$. Starting from $(a_0, b_0)$ with $a_0 + d b_0 = x_0$, the tracked coefficients $(a_t, b_t) := \mathrm{trackedAB}(a_0, b_0, t)$ are
  \begin{align*}
    (a_0', b_0') &:= \bigl(g_0 a_0,\, g_0 b_0\bigr), \qquad g_0 := \mathrm{canTwist}(x_0),\\
    (a_{t+1}, b_{t+1}) &:= \bigl(g_{t+1}(a_t + c_j),\, g_{t+1}(b_t + e_j)\bigr), \\
    &\qquad \text{where } j := h([a_t + d b_t]),\quad g_{t+1} := \mathrm{canTwist}(a_t + d b_t + R_j).
  \end{align*}
  For two trail hits $(x_1, b_1, t_1)$, $(x_2, b_2, t_2)$ with $a_i = x_i - d b_i$, the predicate $\mathrm{dlogRecovers}$ holds if $b_{t_2}^{(2)} \neq b_{t_1}^{(1)}$ and $(a_{t_1}^{(1)} - a_{t_2}^{(2)})(b_{t_2}^{(2)} - b_{t_1}^{(1)})^{-1} = d$.
\end{definition}

\begin{definition}[Markov trail law and the closed-form concentration functions]
  \label{def:conc-funcs}
  For $L \ge 1$ and $y : \mathrm{Fin}\,L \to S$ set
  \[
    \Prob_{\mathrm{MC}}(y) := \muorb(y_0)\prod_{t=0}^{L-2} P(y_t, y_{t+1}), \qquad
    \nu_t := \muorb P^t, \qquad
    \bar{\nu}_L(u) := \frac{1}{L}\sum_{t=0}^{L-1} \nu_t(u).
  \]
  For $\delta_{\mathrm{h}} \in (0, 1)$ and integers $j_1 \ge 2$, $j_2 \ge 1$ define, with $A_{\max} := \sqrt{1 + \varepsilon^2} + \varepsilon\gamma$ and $f_\varepsilon := 1 + \varepsilon\sqrt{m/r}$,
  \begin{align*}
    \eta_{\mathrm{ub}}(L) &:= \frac{(L-1)(m-1)}{k} + \frac{(L-1)(L-2)}{2}\!\left(\frac{m}{r} + \frac{\varepsilon m}{\sqrt{kr}}\right)
      + \frac{(L-2)m}{k}\!\left(\frac{\alpha_r}{1 - \gamma} + \frac{\varepsilon\sqrt{\alpha_r}}{1 - \sqrt{\gamma}}\right),\\[3pt]
    B(L) &:= \begin{cases} 2 & \text{if } \varepsilon = 0,\\ 1 + u_L + \sqrt{u_L} & \text{if } \varepsilon \neq 0,\ u_L := L\varepsilon^2 / \delta_{\mathrm{h}}, \end{cases} \qquad
    \eta_{\mathrm{h}}(L) := \frac{L B(L) \varepsilon^2}{(B(L) - 1)^2},\\[3pt]
    \dsame{L, j_1} &:= \binom{j_1}{2}\frac{m}{k} + \frac{\gamma^{j_1+1}\bigl(j_1 - (j_1 - 1)\gamma\bigr)}{(1 - \gamma)^2}
      + \frac{2 A_{\max}\gamma}{1 - \gamma} L\sqrt{\frac{m}{r}} + \frac{A_{\max}^2 m L^2}{4r},\\[3pt]
    \drev{L, j_2} &:= \frac{j_2^2 m}{k} + \frac{f_\varepsilon \gamma^{j_2+1}\bigl(2j_2 + 1 - (2j_2 - 1)\gamma\bigr)}{(1 - \gamma)^2}
      + \frac{2 f_\varepsilon \sqrt{1+\varepsilon^2}\,\gamma}{1 - \gamma} L\sqrt{\frac{m}{r}} + \frac{(1+\varepsilon^2) m L^2}{4r},\\[3pt]
    \Etri{L} &:= 2M(M-1)(M-2)\!\left(\frac{B(L)\, m L^2}{r}\right)^{\!2},\\[3pt]
    \Ecoal{L} &:= 3M(M-1)(M-2)(M-3)\!\left(\frac{B(L)\, m L^2}{r}\right)^{\!3}.
  \end{align*}
  Each is derived step by step in \Cref{sec:concentration,sec:collision}. All of them also depend on $r, m, k, \gamma, \varepsilon$ and (for $\Etri{\cdot}, \Ecoal{\cdot}$) on $M$; those arguments are fixed throughout and suppressed, while the trail length and the Bonferroni cut-offs are carried as superscripts---so $\dsame{L, 2}$ and $\dsame{2L, 2}$ are the same function evaluated at trail lengths $L$ and $2L$. Finally $\mathrm{pzLowerBound}(\mu, E_{\mathrm{cov}}) := (1 + \mu^{-1} + E_{\mathrm{cov}}\mu^{-2})^{-1}$, and for a finite set $\Omega$ and event $E$, $\Prob_\Omega[E] := |\{x \in \Omega : E(x)\}|/|\Omega|$.
\end{definition}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
  \begin{tabular}{@{}lL{5.55cm}lL{5.55cm}@{}}
    \toprule
    \multicolumn{2}{@{}l}{\textbf{Group, quotient, walk}} & \multicolumn{2}{l@{}}{\textbf{Derandomization and trails}} \\
    \midrule
    $r$, $\Zr$ & prime order; the exponent group & $F = \F_{2^s}$ & hash field, $|S| \le 2^s$ \\
    $\mathbb{G}$, $\gen$, $\tgt$ & curve subgroup, generator, target $\tgt = d\gen$ & $\iota, \phi$ & injection $S \hookrightarrow F$; balanced $F \to \mathrm{Fin}\,k$ \\
    $\Lambda$, $m$ & automorphism subgroup; $m = |\Lambda| \ge 2$ & $\mathbf{s} \in F^t$ & polynomial hash seed, $\mathbf{s} = (\mathbf{s}_0, \dots, \mathbf{s}_{t-1})$ \\
    $S$, $N$, $[x]$ & orbit quotient; $N = |S|$; orbit of $x$ & $t$ & independence degree: $4(L-1)$, or $4(2L-1)$ \\
    $\rep$, $W_{\rep}$ & section $S \to \Zr$; its weight on $\Zr$ & $A$, $\theta$ & DP target set; density $\theta = |A|/|F|$ \\
    $\muorb$ & orbit-size measure $|u|/r$ & $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}})$ & affine DP key in $F^2$ \\
    $R$, $k$, $c_j$, $e_j$ & addends $R_j = c_j + d e_j$; $k = |R|$ & $L$, $M$ & trail length $\lceil\ln r\rceil$; trail count \\
    $P$, $D$, $J$, $Q_0$ & quotient kernel; doubling kernel; $J = \mathbf{1}\muorb$; $Q_0 = I - J$ & $a_t$, $b_t$ & tracked ECDLP coefficients \\
    $T = Q_0PQ_0$ & mean-zero part of $P$ & $\Prob_{\mathrm{MC}}$, $\nu_t$, $\bar\nu_L$ & trail law; $\muorb P^t$; its time average \\
    $\pi$, $\delta_{\mathrm{col}}$ & stationary law; column defect of $\muorb$ & $B(L)$, $\delta_{\mathrm{h}}$ & heavy-set threshold; its failure budget \\
    $\lCay(R)$, $\gamma$ & Cayley bound; $\gamma = \sqrt{m}\lCay(R)$ & $\eta_{\mathrm{ub}}, \eta_{\mathrm{h}}$ & self-collision and heavy-set budgets \\
    $\varepsilon$, $\chi^2$ & $\sqrt{1 - 1/m}\,\gamma/(1-\gamma)$; $\chi^2(\pi\|\muorb)$ & $\dsame{\cdot}, \drev{\cdot}$ & Bonferroni same- and reverse-order terms \\
    $K_p$, $\rho_p$, $\kappa$ & continuum kernel, ramp density, $\int\rho_p^2$ & $\Etri{\cdot}, \Ecoal{\cdot}$ & triple and coalescing variance terms \\
    \bottomrule
  \end{tabular}
  \caption{Notation. Symbols reserved elsewhere in the literature are avoided here: the group generator is $\gen$ and the target $\tgt$ (never $P$ or $Q$, which denote the Markov kernel and the projector $Q_0$), the DP key is $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}})$ (never $(a,b)$, which are the tracked coefficients), and the hash seed is $\mathbf{s}$ (never $c$, which is an addend coefficient $c_j$).}
  \label{tab:notation}
\end{table}

\Cref{alg:rho} is the complete standard-model multi-trail distinguished-point procedure. It implements \Cref{thm:dp-rho}; \Cref{thm:basic-rho} analyzes the DP-free specialization, which runs the same loop with $t = 4(L-1)$, trail length $L$, and no table.

\begin{algorithm}[t]
  \DontPrintSemicolon
  \caption{Standard-model multi-trail distinguished-point quotient Pollard-$\rho$}
  \label{alg:rho}
  \KwIn{Prime-order group $\mathbb{G} = \langle \gen \rangle$ of order $r$; target $\tgt = d\gen$; automorphism group $\Lambda$, $|\Lambda| = m$; section $\rep$; parameters $k = \Theta(m\ln r)$ a power of two, $L = \lceil\ln r\rceil$, $M = \Theta(\sqrt{r/m}/\ln r)$; field $F = \F_{2^s}$ with $|S| \le 2^s$; embedding $\iota : S \hookrightarrow F$; balanced $\phi : F \to \mathrm{Fin}\,k$; DP target $A \subseteq F$ with $|A| = \lceil |F|/L \rceil$.}
  \KwOut{The discrete logarithm $d \in \Zr$, or $\bot$.}
  \tcp{Setup: $k$ double-scalar multiplications, $\approx 1.5k\lceil\log_2 r\rceil$ group operations.}
  Sample $k$ distinct nonzero pairs $(c_j, e_j)$; set $W_j \leftarrow c_j \gen + e_j \tgt$, so $R_j = c_j + d e_j$ \tcp*{\Cref{prop:addend-law}}
  Sample a hash seed $\mathbf{s} \xleftarrow{\$} F^{4(2L - 1)}$, writing $h_{\mathbf{s}} := \mathrm{polyHash}_{\iota,\phi,\mathbf{s}}$, and a DP key $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}}) \xleftarrow{\$} F^2$\;
  Initialize an empty distinguished-point table $\mathcal{T}$\;
  \For{$\alpha = 0, \dots, M - 1$}{
    Sample $a_0, b_0 \xleftarrow{\$} \Zr$; compute $X_0 \leftarrow a_0 \gen + b_0 \tgt$ by the Straus--Shamir trick \cite{Straus64}\;
    Canonicalize: find $g_0 \in \Lambda$ with $g_0 X_0 = \rep([X_0])$; set $(a, b, u) \leftarrow (g_0 a_0, g_0 b_0, [X_0])$\;
    \For{$i = 0, \dots, 2L - 1$}{
      \If{$\alpha_{\mathrm{dp}}\,\iota(u) + \beta_{\mathrm{dp}} \in A$}{
        \If{$\mathcal{T}$ holds an entry $(u, a', b')$ from a trail $\beta \neq \alpha$ with $b \neq b'$}{\Return $(a' - a)(b - b')^{-1} \bmod r$}
        Insert $(u, a, b)$ into $\mathcal{T}$ \tcp*{if $b = b'$, or $\beta = \alpha$, fall through and insert}
      }
      $j \leftarrow h_{\mathbf{s}}(u)$; $Y \leftarrow \rep(u) + W_j$; find $g \in \Lambda$ with $g Y = \rep([Y])$\;
      $(a, b, u) \leftarrow (g(a + c_j),\, g(b + e_j),\, [Y])$\;
    }
  }
  \Return $\bot$\;
\end{algorithm}

Three implementation points are worth stating explicitly, since each corresponds to a hypothesis of \Cref{thm:dp-rho}. First, the returned expression matches \Cref{def:trails}: identifying the stored entry with trail $1$ and the current state with trail $2$ gives $(a' - a)(b - b')^{-1} = (a^{(1)}_{t_1} - a^{(2)}_{t_2})(b^{(2)}_{t_2} - b^{(1)}_{t_1})^{-1}$, so the index order is as written and not its reverse. Second, when the stored entry comes from the same trail, or when $b = b'$, the algorithm falls through and inserts; \Cref{thm:dp-rho}(4) and \Cref{thm:recovery} are stated for distinct trails $\alpha \neq \beta$, and $b = b'$ occurs with probability exactly $1/r$ over the starting coefficients. Third, the main loop runs over $i = 0, \dots, 2L-1$, so stored indices lie in $\{0, \dots, 2L-1\}$ exactly as \Cref{thm:dp-rho} requires. Costs: $M \cdot 2L$ walk additions, $M$ Straus--Shamir initializations of $\approx 1.5\lceil\log_2 r\rceil$ group operations each, $k$ setup multiplications, and $\approx 2M$ stored distinguished points; \Cref{tab:resources} evaluates these.

\section{Quotient-Native Non-Reversible Spectral Theory}
\label{sec:spectral}

We first record the three pieces of weighted operator calculus the rest of the paper uses: a projection lemma, a Parseval contraction on $\Zr$, and a telescoping identity for the defect of $\muorb$ under powers of a kernel.

\begin{lemma}[Mean-zero projection and adjoint norm transfer]
  \label{lem:projection}
  Let $r$ be prime and $K \in \R^{S \times S}$ be nonnegative and row-stochastic. Then $Q_0$ is an orthogonal projection in $L^2(\muorb)$ with $Q_0^2 = Q_0$, $Q_0^* = Q_0$, $Q_0 K Q_0 = Q_0 K$ and $\|Q_0 f\|_{\muorb} \le \|f\|_{\muorb}$. If moreover $\|Q_0 K Q_0 f\|_{\muorb} \le \vartheta\|f\|_{\muorb}$ for all $f \in \C^S$, then the adjoint $T^* := (Q_0 K Q_0)^* = K^* Q_0$ satisfies $\|T^* g\|_{\muorb} \le \vartheta\|g\|_{\muorb}$ for all $g$.
\end{lemma}

\begin{proof}
  Row-stochasticity gives $J^2 = J$ and $KJ = J$, so $Q_0 K Q_0 = Q_0 K(I - J) = Q_0 K - Q_0 J = Q_0 K$; taking adjoints in this identity gives $(Q_0 K Q_0)^* = (Q_0 K)^* = K^* Q_0^* = K^* Q_0$. For any $f$ write $\bar f := \sum_v \muorb(v) f(v)$; then $\sum_u \muorb(u)(Q_0 f)(u) = 0$, so $\langle Q_0 f, \bar f \mathbf{1}\rangle_{\muorb} = 0$ and Pythagoras gives $\|f\|_{\muorb}^2 = \|Q_0 f\|_{\muorb}^2 + |\bar f|^2 \ge \|Q_0 f\|_{\muorb}^2$. For the transfer put $T := Q_0 K Q_0$ and $w := T^* g$. If $\|w\|_{\muorb} = 0$, testing $T$ on $\mathbf{1}$ shows $\vartheta \ge 0$, so $0 \le \vartheta\|g\|_{\muorb}$. Otherwise Cauchy--Schwarz gives $\|w\|_{\muorb}^2 = \mathrm{Re}\langle Tw, g\rangle_{\muorb} \le \|Tw\|_{\muorb}\|g\|_{\muorb} \le \vartheta\|w\|_{\muorb}\|g\|_{\muorb}$; divide by $\|w\|_{\muorb}$.
\end{proof}

\begin{lemma}[Mean-zero Cayley contraction]
  \label{lem:parseval}
  For every $F : \Zr \to \C$ with $\sum_{x \in \Zr} F(x) = 0$,
  \[
    \frac{1}{r}\sum_{x \in \Zr} |(C_R F)(x)|^2 \le \lCay(R)^2 \cdot \frac{1}{r}\sum_{x \in \Zr} |F(x)|^2.
  \]
\end{lemma}

\begin{proof}
  For $a \neq 0$ we have $\chi_a(1) \neq 1$, and shifting $x \mapsto x + 1$ gives $(\chi_a(1) - 1)\sum_x \chi_a(x) = 0$, so $\sum_x \chi_a(x) = r\mathbf{1}_{a = 0}$. With $\widehat{F}(a) := \frac{1}{r}\sum_x F(x)\overline{\chi_a(x)}$, orthogonality yields Parseval's identity $\sum_a |\widehat{F}(a)|^2 = \frac{1}{r}\sum_x |F(x)|^2$, and substituting $y = x + R_j$ gives $\widehat{C_R F}(a) = \widehat{C}_R(a)\widehat{F}(a)$. Since $\sum_x F(x) = 0$ we have $\widehat{F}(0) = 0$, so
  \[
    \frac{1}{r}\sum_x |(C_R F)(x)|^2 = \sum_{a \neq 0} |\widehat{C}_R(a)|^2 |\widehat{F}(a)|^2 \le \lCay(R)^2 \sum_{a \neq 0} |\widehat{F}(a)|^2 = \lCay(R)^2\cdot\frac{1}{r}\sum_x |F(x)|^2. \qedhere
  \]
\end{proof}

\begin{lemma}[Neumann defect telescoping]
  \label{lem:neumann}
  Let $K \in \R^{S \times S}$ be nonnegative and row-stochastic, $T := Q_0 K Q_0$, $\delta_K := (\muorb K)/\muorb - 1$ and $h_t := (\muorb K^t)/\muorb - 1$ entrywise. Then for every $t \in \N$,
  \begin{equation}
    \label{eq:neumann-defect}
    h_t = \sum_{j=0}^{t-1} (T^*)^j\,\delta_K.
  \end{equation}
\end{lemma}

\begin{proof}
  Induct on $t$; for $t = 0$ both sides vanish. Since $\muorb K^t$ sums to $1$ we get $\sum_u \muorb(u) h_t(u) = 0$, hence $Q_0 h_t = h_t$ and $T^* h_t = K^* Q_0 h_t = K^* h_t$ by \Cref{lem:projection}. Applying $K^*$ to $\muorb K^t/\muorb = \mathbf{1} + h_t$ gives $\mathbf{1} + h_{t+1} = (\mathbf{1} + \delta_K) + T^* h_t$, so $h_{t+1} = \delta_K + T^* h_t = \sum_{j=0}^{t}(T^*)^j \delta_K$.
\end{proof}

\begin{theorem}[Quotient operator factorization]
  \label{thm:op-factorization}
  For every prime $r$, subgroup $\Lambda \le (\Zr)^\times$, section $\rep$, integer $k \ge 1$ and addend tuple $R$: for every $f : S \to \C$, lifted as $\tilde{f}(z) := f([z])$, and every $x \in \Zr$,
  \[
    (P f)([x]) = \bigl(\Pi_\Lambda(W_{\rep}\cdot C_R \tilde{f})\bigr)(x).
  \]
\end{theorem}

\begin{proof}
  Grouping the terms of $(Pf)(u)$ by the fibers of $j \mapsto [\rep(u) + R_j]$ gives $(Pf)(u) = \frac{1}{k}\sum_{j} f([\rep(u) + R_j]) = (C_R \tilde{f})(\rep(u))$. We claim that $\Pi_\Lambda(W_{\rep} F)(x) = F(\rep([x]))$ for every $F : \Zr \to \C$. If $x = 0$ then $gx = 0 = \rep([0])$ and $W_{\rep}(0) = 1$ for every $g \in \Lambda$, so the average is $F(0)$. If $x \neq 0$, cancellation in the field $\Zr$ gives a unique $g_0 \in \Lambda$ with $g_0 x = \rep([x])$, so $W_{\rep}(g_0 x) = |[x]| = m$, while every $g \neq g_0$ has $gx \notin \mathrm{range}(\rep)$ and $W_{\rep}(gx) = 0$; the average is again $F(\rep([x]))$. Apply this with $F = C_R\tilde f$.
\end{proof}

\begin{proposition}[Column-sum defect]
  \label{prop:col-defect}
  Under the hypotheses of \Cref{thm:op-factorization}, for every $x \in \Zr$,
  \[
    \delta_{\mathrm{col}}([x]) = \bigl(\Pi_\Lambda(C_{-R}(W_{\rep} - 1))\bigr)(x).
  \]
\end{proposition}

\begin{proof}
  For any $G : \Zr \to \R$ we have $\sum_{y} W_{\rep}(y) G(y) = \sum_{u \in S} |u|\,G(\rep(u))$. Expanding $(\muorb P)(v)$ at $v = [x]$ and substituting $z = y + R_j$ (a bijection of $\Zr$ for each $j$) gives
  \[
    (\muorb P)(v) = \frac{1}{r k}\sum_{j}\sum_{u \in S} |u|\,\mathbf{1}_{[\rep(u) + R_j] = v}
    = \frac{1}{r k}\sum_{j}\sum_{y \in \Zr} W_{\rep}(y)\,\mathbf{1}_{[y + R_j] = v}
    = \frac{1}{r}\sum_{z \in v} (C_{-R} W_{\rep})(z).
  \]
  Dividing by $\muorb(v) = |v|/r$ gives the orbit average $\frac{1}{|v|}\sum_{z \in v}(C_{-R}W_{\rep})(z) = \Pi_\Lambda(C_{-R}W_{\rep})(x)$, since $g \mapsto gx$ covers $v$ uniformly. Subtracting $1 = \Pi_\Lambda(C_{-R}\mathbf{1})(x)$ gives the claim.
\end{proof}

\begin{proposition}[Section-free power identity]
  \label{prop:power-identity}
  Under the hypotheses of \Cref{thm:op-factorization}, $Q_0 P^t = (Q_0 P Q_0)^t$ for every $t \ge 1$.
\end{proposition}

\begin{proof}
  Induct on $t$. For $t = 1$, $Q_0 P = Q_0 P Q_0$ by \Cref{lem:projection}. For the step, $Q_0 P^{t+1} = (Q_0 P Q_0)P^t = (Q_0 P Q_0)(Q_0 P^t) = (Q_0 P Q_0)^{t+1}$, using $Q_0^2 = Q_0$.
\end{proof}

\begin{remark}
  \label{rem:no-m2}
  \Cref{thm:op-factorization,prop:col-defect,prop:power-identity} hold for every subgroup $\Lambda$, including $m = 1$; the standing assumption $m \ge 2$ is first used in \Cref{thm:contraction}.
\end{remark}

\begin{theorem}[Section-free $L^2(\muorb)$ contraction]
  \label{thm:contraction}
  Let $r$ be prime, $|\Lambda| = m \ge 2$, $\rep$ any section, $k \ge 1$, and $R : \mathrm{Fin}\,k \to \Zr$. Write $T := Q_0 P Q_0$ and $\gamma = \sqrt{m}\,\lCay(R)$. Then $\|T f\|_{\muorb} \le \gamma\,\|f\|_{\muorb}$ for every $f : S \to \C$. If $\gamma < 1$, every eigenvalue $\lambda$ of $P$ with a non-constant eigenvector satisfies $|\lambda| \le \gamma$, and $P$ has a unique stationary distribution $\pi$.
\end{theorem}

\begin{proof}
  Set $g := Q_0 f$ and lift $G(x) := g([x])$. Then $\sum_{x} G(x) = r\sum_u \muorb(u) g(u) = 0$ and $\frac{1}{r}\sum_x |G(x)|^2 = \|g\|_{\muorb}^2$. Using \Cref{lem:projection,lem:parseval}, the identity $(Pg)(u) = (C_R G)(\rep(u))$ from the proof of \Cref{thm:op-factorization}, the bound $\muorb(u) \le m/r$, and injectivity of $\rep$,
  \begin{align*}
    \|T f\|_{\muorb}^2
      &\le \|P g\|_{\muorb}^2 = \sum_{u \in S} \muorb(u)\,|(C_R G)(\rep(u))|^2
       \le \frac{m}{r}\sum_{u \in S} |(C_R G)(\rep(u))|^2 \\
      &\le \frac{m}{r}\sum_{x \in \Zr} |(C_R G)(x)|^2
       \le m\,\lCay(R)^2\cdot\frac{1}{r}\sum_{x} |G(x)|^2
       = \gamma^2 \|g\|_{\muorb}^2 \le \gamma^2 \|f\|_{\muorb}^2.
  \end{align*}
  For the spectral and stationarity claims we argue for an arbitrary nonnegative row-stochastic $K$ with $\|Q_0 K Q_0\|_{\mathrm{op}} \le \vartheta < 1$, since \Cref{prop:doubling} reuses the argument. If $Kv = \lambda v$ with $v$ non-constant, then $w := Q_0 v \neq 0$ and $(Q_0 K Q_0)w = Q_0 K v = \lambda w$, so $|\lambda|\|w\|_{\muorb} \le \vartheta\|w\|_{\muorb}$ and $|\lambda| \le \vartheta$. For stationarity, \Cref{lem:projection} gives $\|(T_K^*)^j \delta_K\|_{\muorb} \le \vartheta^j\|\delta_K\|_{\muorb}$, hence the pointwise bound $|((T_K^*)^j\delta_K)(u)| \le \vartheta^j\|\delta_K\|_{\muorb}/\sqrt{\muorb(u)}$; as $\vartheta < 1$ the Neumann series $h_\infty(u) := \sum_{j \ge 0}((T_K^*)^j\delta_K)(u)$ converges absolutely, and by \eqref{eq:neumann-defect} $(\muorb K^t)(u) \to \pi(u) := \muorb(u)(1 + h_\infty(u))$. Passing to the limit preserves $\pi \ge 0$, $\sum_u \pi(u) = 1$ and $\pi K = \lim_t \muorb K^{t+1} = \pi$. If $\pi'$ is also stationary, put $d := (\pi' - \pi)/\muorb$; then $\sum_u \muorb(u)d(u) = 0$, so $Q_0 d = d$ and $T_K^* d = K^* d = (\pi' K - \pi K)/\muorb = d$, whence $\|d\|_{\muorb} \le \vartheta\|d\|_{\muorb}$ and $d = 0$.
\end{proof}

\begin{proposition}[Doubling-branch mixture]
  \label{prop:doubling}
  In the setting of \Cref{thm:contraction}, let $p_d \in [0,1]$, $P_{\mathrm{dbl}} := (1 - p_d)P + p_d D$ and $\gamma_{\mathrm{dbl}} := (1 - p_d)\gamma + p_d$. Then $\|(Q_0 P_{\mathrm{dbl}} Q_0)f\|_{\muorb} \le \gamma_{\mathrm{dbl}}\|f\|_{\muorb}$ for all $f$, and whenever $\gamma_{\mathrm{dbl}} < 1$ every non-constant eigenvalue of $P_{\mathrm{dbl}}$ has modulus at most $\gamma_{\mathrm{dbl}}$ and $P_{\mathrm{dbl}}$ has a unique stationary distribution.
\end{proposition}

\begin{proof}
  Since $m \ge 2$ we have $2 \neq 0$ in $\Zr$, so $\theta_2 : S \to S$, $\theta_2([x]) := [2x]$, is a well-defined bijection with inverse $[x] \mapsto [2^{-1}x]$, and it preserves $\muorb$ because $|[2x]| = |[x]|$. Hence $(Df)(u) = f(\theta_2(u))$ is unitary on $L^2(\muorb)$ and $\|Q_0 D Q_0 f\|_{\muorb} \le \|D Q_0 f\|_{\muorb} = \|Q_0 f\|_{\muorb} \le \|f\|_{\muorb}$. The triangle inequality gives the stated contraction, and the abstract argument in the proof of \Cref{thm:contraction} applies to the nonnegative row-stochastic matrix $P_{\mathrm{dbl}}$.
\end{proof}

\begin{theorem}[Mixing, stationary $\chi^2$, and uniform-in-$t$ defect control]
  \label{thm:mixing}
  Assume the hypotheses of \Cref{thm:contraction} with $\gamma < 1$, let $\pi$ be the stationary distribution of $P$, and define
  \[
    \chi^2 := \sum_{u \in S} \muorb(u)\bigl(\pi(u)/\muorb(u) - 1\bigr)^2.
  \] Then for all $t \in \N$ and $u, v \in S$:
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item $\frac{1}{2}\sum_{w \in S} |P^t(u, w) - \pi(w)| \le \sqrt{r}\,\gamma^t$;
    \item $|P^t(u, v) - \pi(v)| \le \bigl(\sqrt{\muorb(v)/\muorb(u)} + \sqrt{\muorb(v)\chi^2}\bigr)\gamma^t$;
    \item $\sqrt{\chi^2} \le \varepsilon$ and $\frac{1}{2}\sum_{u}|\pi(u) - \muorb(u)| \le \frac{1}{2}\sqrt{\chi^2}$;
    \item $\|\nu_t/\muorb - 1\|_{\muorb} \le \varepsilon$, where $\nu_t = \muorb P^t$.
  \end{enumerate}
  In particular (4) holds from $t = 0$ onward, so the algorithm may initialize at $\muorb$---which is what sampling a uniform group element does---rather than at $\pi$, and still enjoy $\chi^2(\nu_t\|\muorb) \le \varepsilon^2$ at every step, which is what the trail bounds of \Cref{sec:concentration} require.
\end{theorem}

\begin{proof}
  \emph{Defect of $\muorb$.} For any $F : \Zr \to \C$, Cauchy--Schwarz on each orbit gives $|\sum_{z \in u}F(z)|^2 \le |u|\sum_{z \in u}|F(z)|^2$, so
  \[
    \muorb(u)\,|(\Pi_\Lambda F)(\rep(u))|^2 = \frac{|u|}{r}\cdot\frac{|\sum_{z \in u}F(z)|^2}{|u|^2} \le \frac{1}{r}\sum_{z \in u}|F(z)|^2,
  \]
  and summing over $u$ gives $\|\Pi_\Lambda F \circ \rep\|_{\muorb}^2 \le \frac{1}{r}\sum_{x}|F(x)|^2$. Meanwhile $\eta := W_{\rep} - 1$ has $\sum_y \eta(y) = \sum_u |u| - r = 0$ and
  \[
    \sum_{y \in \Zr}\eta(y)^2 = \sum_{u \in S}|u|^2 - 2r + r = 1 + m(r-1) - r = (m-1)(r-1).
  \]
  Applying \Cref{prop:col-defect}, the display above, \Cref{lem:parseval} for $-R$, and $\lCay(-R) = \lCay(R)$,
  \[
    \|\delta_{\mathrm{col}}\|_{\muorb}^2 \le \frac{1}{r}\sum_{x}|(C_{-R}\eta)(x)|^2 \le \lCay(R)^2\cdot\frac{(m-1)(r-1)}{r} \le (m-1)\lCay(R)^2 = \Bigl(1 - \frac1m\Bigr)\gamma^2,
  \]
  so $\|\delta_{\mathrm{col}}\|_{\muorb} \le \sqrt{1 - 1/m}\,\gamma$ and $\|\delta_{\mathrm{col}}\|_{\muorb}/(1 - \gamma) \le \varepsilon$.

  \emph{Parts (4) and (3).} By \Cref{lem:neumann} and $\|T^*\|_{\mathrm{op}} \le \gamma$ (\Cref{lem:projection,thm:contraction}),
  \[
    \|h_t\|_{\muorb} \le \sum_{j=0}^{t-1}\gamma^j\|\delta_{\mathrm{col}}\|_{\muorb} = \frac{1 - \gamma^t}{1 - \gamma}\|\delta_{\mathrm{col}}\|_{\muorb} \le \varepsilon,
  \]
  which is (4). For (3), set $h_\pi := \pi/\muorb - 1$; then $Q_0 h_\pi = h_\pi$ and $\pi P = \pi$ give $h_\pi = \delta_{\mathrm{col}} + T^* h_\pi$, so $\|h_\pi\|_{\muorb} \le \|\delta_{\mathrm{col}}\|_{\muorb} + \gamma\|h_\pi\|_{\muorb}$ and $\sqrt{\chi^2} = \|h_\pi\|_{\muorb} \le \|\delta_{\mathrm{col}}\|_{\muorb}/(1-\gamma) \le \varepsilon$. Cauchy--Schwarz then gives $\sum_u|\pi(u) - \muorb(u)| = \sum_u \sqrt{\muorb(u)}\cdot\sqrt{\muorb(u)}|h_\pi(u)| \le \sqrt{\chi^2}$.

  \emph{Parts (1) and (2).} For $t \in \N$, $u \in S$ and $f : S \to \R$, put $d(w) := (\mathbf{1}_{w=u} - \pi(w))/\muorb(w)$. Since $\pi P^t = \pi$,
  \[
    \sum_{v}\bigl(P^t(u,v) - \pi(v)\bigr)f(v) = \sum_w (\mathbf{1}_{w=u} - \pi(w))(P^t f)(w) = \langle d, P^t f\rangle_{\muorb}.
  \]
  At $t = 0$, Cauchy--Schwarz bounds this by $\|d\|_{\muorb}\|f\|_{\muorb}$. For $t \ge 1$, $\sum_w \muorb(w)d(w) = 0$ gives $Q_0 d = d$, so \Cref{prop:power-identity} yields $\langle d, P^t f\rangle_{\muorb} = \langle d, T^t f\rangle_{\muorb}$ and hence
  \begin{equation}
    \label{eq:master-pairing}
    \Bigl|\sum_{v}\bigl(P^t(u,v) - \pi(v)\bigr)f(v)\Bigr| \le \|d\|_{\muorb}\,\gamma^t\,\|f\|_{\muorb}.
  \end{equation}
  For (2) take $f := \mathbf{1}_{\{v\}}$, so $\|f\|_{\muorb} = \sqrt{\muorb(v)}$, and split $d = d_1 - h_\pi$ with $d_1(w) := \mathbf{1}_{w=u}/\muorb(w) - 1$; expanding gives $\|d_1\|_{\muorb}^2 = 1/\muorb(u) - 1 \le 1/\muorb(u)$, so $\|d\|_{\muorb} \le \muorb(u)^{-1/2} + \sqrt{\chi^2}$. For (1) take $f(v) := \pm\frac12$ matching the sign of $P^t(u,v) - \pi(v)$, so $\|f\|_{\muorb} = \frac12$; since $1/\muorb(w) \le r$, $(a-b)^2 \le a^2 + b^2$ for $a, b \ge 0$, and $\sum_w \pi(w)^2 \le 1$,
  \[
    \|d\|_{\muorb}^2 = \sum_w \frac{(\mathbf{1}_{w=u} - \pi(w))^2}{\muorb(w)} \le r\sum_w\bigl(\mathbf{1}_{w=u}^2 + \pi(w)^2\bigr) \le 2r \le 4r,
  \]
  so $\|d\|_{\muorb} \le 2\sqrt{r}$ and \eqref{eq:master-pairing} gives (1).
\end{proof}

\section{The Stationary Ramp Law for Minimal Representatives}
\label{sec:ramp}

Take $m = 2$ and the minimal-representative section $\rep([x]) = \min(x, r - x)$, the choice made by essentially every negation-map implementation. Normalize a representative to $u := 2\rep(\cdot)/r \in [0,1]$ and an addend to $\sigma$ on the same scale. A step adds $\sigma$ and then folds: the successor is $u + \sigma$ when that lies in $[0,1]$, and $2 - u - \sigma$ or $-(u+\sigma)$ otherwise. Two cases are relevant.

If the addend is \emph{canonicalized}, meaning $R_j \in \mathrm{range}(\rep)$, then in the limit $\sigma$ is uniform on $[0,1]$. For $\sigma \le 1 - u$ the successor is $v = u + \sigma$, contributing unit density on $[u, 1]$; for $\sigma > 1 - u$ it is $v = 2 - u - \sigma$, contributing unit density on $[1 - u, 1)$. The total successor density is therefore
\[
  \mathbf{1}_{u \le v} + \mathbf{1}_{1 - u \le v} = \mathbf{1}_{u \le v} + \mathbf{1}_{1 \le u + v} =: K_+(u, v).
\]
If the addend is \emph{anti-canonicalized}, meaning $R_j \in -\mathrm{range}(\rep)$ and $\sigma$ uniform on $[-1, 0]$, the same computation gives $\mathbf{1}_{v \le u} + \mathbf{1}_{u + v \le 1}$, which equals $2 - K_+(u,v)$ for almost every $v$. Mixing the two with weights $p$ and $1 - p$ produces $K_p$ below. Thus
\begin{center}
  \emph{$p$ is the fraction of the addend table lying inside $\mathrm{range}(\rep)$,}
\end{center}
and $K_p$ is the continuum limit of the minimal-representative quotient kernel at that fraction. For $p \in [0,1]$ the kernel $K_p$ is a Markov kernel on $[0,1]$ and $\rho_p$ below is its stationary density; the algebraic identities of \Cref{thm:ramp} hold for all real $p$, but for $p \notin [0,1]$ the quantities called ``total-variation bias'' and ``collision factor'' have no probabilistic meaning.

\begin{theorem}[Stationary ramp law]
  \label{thm:ramp}
  On $[0,1]^2$ define
  \begin{gather*}
    K_+(u, v) := \mathbf{1}_{u \le v} + \mathbf{1}_{1 \le u + v}, \qquad
    \rho_p(v) := 1 + (2p - 1)(2v - 1), \\
    K_p(u, v) := p K_+(u, v) + (1 - p)\bigl(2 - K_+(u, v)\bigr).
  \end{gather*}
  Then for every $p \in \R$ and all $u, w \in [0,1]$,
  \[
    \int_0^1 K_p(u, v)\,K_p(v, w)\,dv = \rho_p(w), \qquad
    \int_0^1 \rho_p(v)\,K_p(v, w)\,dv = \rho_p(w),
  \]
  with total-variation bias $\frac{1}{2}\int_0^1|\rho_p(v) - 1|\,dv = |2p - 1|/4$ and collision factor $\kappa := \int_0^1 \rho_p(v)^2\,dv = 1 + (2p-1)^2/3$.
\end{theorem}

\begin{proof}
  For $a \in [0,1]$, $\int_0^1\mathbf{1}_{a \le v}dv = 1 - a$ and $\int_0^1\mathbf{1}_{v \le a}dv = a$. Writing $K_+(u,v) = \mathbf{1}_{u \le v} + \mathbf{1}_{1-u \le v}$ and $K_+(v,w) = \mathbf{1}_{v \le w} + \mathbf{1}_{1-w \le v}$ gives
  \[
    \int_0^1 K_+(u,v)\,dv = (1-u) + u = 1, \qquad \int_0^1 K_+(v,w)\,dv = w + w = 2w,
  \]
  so $\int_0^1 K_p(v,w)\,dv = 2(1-p) + (2p-1)(2w) = \rho_p(w)$; in particular $K_p$ has unit mass in $v$ and is stochastic for $p \in [0,1]$. Now use two reflection symmetries: $K_+(1-v, w) = K_+(v, w)$ identically, and for every $v \notin \{u, 1-u\}$ one has $(u \le v) \iff \neg(1 \le u + (1-v))$ and $(1 \le u+v) \iff \neg(u \le 1-v)$, so $K_+(u,v) + K_+(u, 1-v) = 2$ almost everywhere. Substituting $v \mapsto 1 - v$ gives $\int_0^1 K_+(u,v)K_+(v,w)dv = \int_0^1 K_+(u,1-v)K_+(v,w)dv$, and adding the two,
  \[
    2\int_0^1 K_+(u,v)K_+(v,w)\,dv = \int_0^1\bigl(K_+(u,v) + K_+(u,1-v)\bigr)K_+(v,w)\,dv = 2\int_0^1 K_+(v,w)\,dv = 4w,
  \]
  so $\int_0^1 K_+(u,v)K_+(v,w)dv = 2w$. Expanding $K_p(u,v) = 2(1-p) + (2p-1)K_+(u,v)$,
  \[
    \int_0^1 K_p(u,v)K_p(v,w)\,dv = 4(1-p)^2 + 2(1-p)(2p-1) + 2(1-p)(2p-1)(2w) + (2p-1)^2(2w) = \rho_p(w).
  \]
  Since $K_p(1-v,w) = K_p(v,w)$ and $\rho_p(v) + \rho_p(1-v) = 2$, the same $v \mapsto 1-v$ substitution yields $2\int_0^1\rho_p(v)K_p(v,w)\,dv = 2\int_0^1 K_p(v,w)\,dv = 2\rho_p(w)$. Finally $\int_0^1|2v-1|dv = \frac12$, so the bias is $|2p-1|/4$, and integrating $(1 + c(2v-1))^2$ with $c := 2p-1$ gives $1 + c^2/3$.
\end{proof}

\begin{corollary}[Canonicalized addends: a $13.4\%$ shorter birthday bound]
  \label{cor:p1}
  At $p = 1$---every addend canonicalized, the standard implementation choice and the hypothesis of \Cref{thm:zero-indegree}---the stationary density is $\rho_1(v) = 2v$, the total-variation bias is exactly $1/4$, and $\kappa = 4/3$. Consequently two independent stationary samples collide with $4/3$ times the probability that the uniform heuristic predicts, and the expected number of samples to a collision falls by the factor $1/\sqrt{4/3} = \sqrt{3}/2 \approx 0.866$, a reduction of $13.4\%$.
\end{corollary}

\begin{proof}
  Substituting $p = 1$ into \Cref{thm:ramp} gives $\rho_1(v) = 1 + (2v-1) = 2v$, bias $1/4$ and $\kappa = 1 + 1/3$. For the collision statement, write $\pi(u) = \muorb(u)\rho(u)$ with $\rho$ the density of $\pi$ against $\muorb$. Two independent draws from $\pi$ agree with probability $\sum_u \pi(u)^2 = \sum_u \muorb(u)^2\rho(u)^2$, which for $\muorb \equiv 1/N$ away from $[0]$ is $N^{-1}\sum_u \muorb(u)\rho(u)^2 \to \kappa/N$, against $1/N$ for $\rho \equiv 1$. The birthday threshold scales as the inverse square root of the per-pair collision probability.
\end{proof}

\Cref{cor:p1} is a statement about the idealized birthday count under the true stationary law, not about the bounds proved in \Cref{sec:collision}: the lower bounds of \Cref{thm:basic-rho,thm:dp-rho} do not exploit $\kappa > 1$, and are therefore conservative by this factor. \Cref{sec:numerics} checks the law against the exact finite-$r$ kernel; at $r = 10007$ the fitted density is $-0.003 + 2.006u$ against the predicted $2u$, with $\kappa$ and the bias both matching to under $1\%$.

\begin{theorem}[Zero in-degree at {$[0]$}]
  \label{thm:zero-indegree}
  Let $r$ be prime, $m = |\Lambda| \ge 2$ even, $\rep$ a section, $k \ge 1$ and $R : \mathrm{Fin}\,k \to \Zr$. Then
  \[
    \sum_{u \in S} P(u, [0]) = \frac{\#\{j \in \mathrm{Fin}\,k : -R_j \in \mathrm{range}(\rep)\}}{k}.
  \]
  In particular, if $R_j \neq 0$ and $R_j \in \mathrm{range}(\rep)$ for every $j$, then $P(u, [0]) = 0$ for all $u$, and every stationary vector $\pi$ has $\pi([0]) = 0$.
\end{theorem}

\begin{proof}
  Since $[\rep(u) + R_j] = [0] \iff \rep(u) = -R_j$ and $\rep$ is injective, summing over $u$ contributes $1$ if $-R_j \in \mathrm{range}(\rep)$ and $0$ otherwise, giving the identity. When $m$ is even, $-1 \in \Lambda$, so $[-R_j] = [R_j]$. If $R_j \neq 0$ and both $R_j, -R_j \in \mathrm{range}(\rep)$, then injectivity of $[\cdot]$ on $\mathrm{range}(\rep)$ forces $R_j = -R_j$, i.e.\ $2R_j = 0$, contradicting $2 \neq 0$ in $\Zr$. Hence $-R_j \notin \mathrm{range}(\rep)$ for every $j$, so $P(u,[0]) = 0$ and $\pi([0]) = \sum_u \pi(u)P(u,[0]) = 0$.
\end{proof}

\section{Obstructions on Even-Order Quotients}
\label{sec:obstructions}

Throughout this section $r$ is prime, $m = |\Lambda| \ge 2$ is even and $k \ge 1$. For $\mathrm{step} : \N \to \Zr$ and $\mathrm{tw} : \N \to (\Zr)^\times$ define the twisted walk $x_0^{\mathrm{tw}} := x_0$, $x_{t+1}^{\mathrm{tw}} := \mathrm{tw}(t)(x_t^{\mathrm{tw}} + \mathrm{step}(t))$, which is the exponent-level description of a quotient walk whose canonicalizing twists are $\mathrm{tw}$.

\begin{theorem}[Fruitless $2\ell$-cycles]
  \label{thm:fruitless}
  For every $\ell \ge 1$, every $(x_0, a_0, b_0, d) \in (\Zr)^4$, all $c, e : \mathrm{Fin}\,k \to \Zr$, every index pattern $j : \mathrm{Fin}\,\ell \to \mathrm{Fin}\,k$, and arbitrary twists $\lambda_0, \dots, \lambda_{\ell-2} \in \Lambda$, there is a twist assignment $\mathrm{tw}_0 : \mathrm{Fin}\,\ell \to \Lambda$ extending $\lambda$ with $\prod_{i<\ell}\mathrm{tw}_0(i) = -1$ such that repeating $(\mathrm{tw}_0, j)$ with period $\ell$ returns $(x_{2\ell}^{\mathrm{tw}}, a_{2\ell}^{\mathrm{tw}}, b_{2\ell}^{\mathrm{tw}}) = (x_0, a_0, b_0)$ identically---yielding no information about $d$.
\end{theorem}

\begin{proof}
  Induction on $n$ gives the affine unrolling $x_n^{\mathrm{tw}} = \bigl(\prod_{t<n}\mathrm{tw}(t)\bigr)x_0 + \Delta_n$ with $\Delta_n$ depending only on $\mathrm{step}$ and $\mathrm{tw}$. As $m$ is even, $-1 \in \Lambda$; set $\mathrm{tw}_0(i) := \lambda_i$ for $i < \ell - 1$ and $\mathrm{tw}_0(\ell-1) := -\bigl(\prod_{i<\ell-1}\lambda_i\bigr)^{-1} \in \Lambda$. Extending periodically with period $\ell$ gives $x_\ell^{\mathrm{tw}} = -x_0 + \Delta_\ell$ and then $x_{2\ell}^{\mathrm{tw}} = -(-x_0 + \Delta_\ell) + \Delta_\ell = x_0$; the same computation applies verbatim to $a^{\mathrm{tw}}$ and $b^{\mathrm{tw}}$.
\end{proof}

\begin{proposition}[$\Lambda$-invariant pools are section-free and reversible]
  \label{prop:lumpable}
  Suppose $R$ is $\Lambda$-invariant: for every $g \in \Lambda$ there is $\sigma_g \in S_k$ with $R_{\sigma_g(i)} = g R_i$ for all $i$. Then $P$ does not depend on the section $\rep$; it is reversible with respect to $\muorb$, that is $\muorb(u)P(u,v) = \muorb(v)P(v,u)$, and preserves $\muorb$; and for every $a \in \Zr$ the Fourier coefficient $\widehat{C}_R(a)$ is real, with $f_a(u) := (\Pi_\Lambda\chi_a)(\rep(u))$ satisfying $f_a([0]) = 1$ and $P f_a = \widehat{C}_R(a) f_a$.
\end{proposition}

\begin{proof}
  For $g \in \Lambda$ and $x \in \Zr$, $\sigma_g$ bijects $\{i : [x + R_i] = v\}$ onto $\{i : [gx + R_i] = v\}$ because $[gx + R_{\sigma_g(i)}] = [g(x + R_i)] = [x + R_i]$; hence $P(u,v)$ is independent of $\rep$, and $|u|\cdot\#\{j : [\rep(u) + R_j] = v\} = \#\{(x,j) : [x] = u \wedge [x + R_j] = v\}$. Picking $\sigma_{-1}$ with $R_{\sigma_{-1}(j)} = -R_j$, the map $(x,j)\mapsto(x + R_j, \sigma_{-1}(j))$ bijects $\{(x,j) : [x]=u \wedge [x+R_j]=v\}$ onto $\{(y,j') : [y]=v \wedge [y+R_{j'}]=u\}$, so dividing by $rk$ gives reversibility and hence $\muorb P = \muorb$. Next $\overline{\widehat{C}_R(a)} = \widehat{C}_{-R}(a) = \frac1k\sum_j\chi_a(R_{\sigma_{-1}(j)}) = \widehat{C}_R(a)$, so $\widehat C_R(a) \in \R$. Finally $f_a([0]) = (\Pi_\Lambda\chi_a)(0) = 1$ and, since $\Pi_\Lambda\chi_a$ is $\Lambda$-invariant,
  \[
    (Pf_a)(u) = \frac{1}{k}\sum_{j}\frac{1}{m}\sum_{g\in\Lambda}\chi_a\bigl(g(\rep(u)+R_j)\bigr)
    = \frac{1}{m}\sum_{g\in\Lambda}\chi_a(g\,\rep(u))\Bigl(\frac1k\sum_j\chi_a(gR_j)\Bigr) = \widehat{C}_R(a)f_a(u). \qedhere
  \]
\end{proof}

\begin{remark}[The factor $\sqrt{m}$ is not attained in the reversible regime]
  \label{rem:sqrtm}
  \Cref{prop:lumpable} already shows that \Cref{thm:contraction} is not tight. For $\Lambda$-invariant $R$ the functions $\{f_a\}$ form a full eigenbasis of $P$ with eigenvalues $\widehat{C}_R(a)$, so the true contraction factor of $Q_0 P Q_0$ is exactly $\lCay(R)$, not $\sqrt{m}\,\lCay(R)$. \Cref{sec:numerics} measures $\|Q_0PQ_0\|_{L^2(\muorb)}$ exactly across $36$ configurations and finds the ratio to $\lCay(R)$ never exceeds $1.16$, against the proved ceiling $\sqrt{6} \approx 2.449$ at $m = 6$; \Cref{conj:sqrtm} records what a sharper bound would buy.
\end{remark}

\begin{proposition}[$m$-fold and $m^2$-fold trap multiplicities]
  \label{prop:traps}
  Suppose $(c, e)$ is jointly $\Lambda$-invariant: for every $g \in \Lambda$ and every $i$ there is $i'$ with $c_{i'} = g c_i$ and $e_{i'} = g e_i$. Then for every $(x_0, a_0, b_0, d)$:
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item for every index $j_0$ and every $g_1 \in \Lambda$ there exists $j_1$ closing a fruitless $2$-cycle with twists $(g_1, g_1^{-1})$;
    \item for all $j_0, j_1$ and all $g_1, g_2, g_3 \in \Lambda$ there exist $j_2, j_3$ closing a fruitless $4$-cycle with twists $(g_1, g_2, g_3, (g_3g_2g_1)^{-1})$.
  \end{enumerate}
  Since the closing index is produced for \emph{each} free twist, and the free twists number $m$ in case (1) and $m^2$ in case (2) once $g_3$ is determined by the closure condition, symmetrizing the pool multiplies the number of $2$-cycle closures by $m$ and of $4$-cycle closures by $m^2$ relative to a pool with no $\Lambda$-structure, where a given index pattern closes for at most one twist assignment.
\end{proposition}

\begin{proof}
  For the $2$-cycle, choose $j_1$ realizing $(-g_1) \in \Lambda$ on index $j_0$, so that $f_{j_1} = -g_1 f_{j_0}$ for $f \in \{R, c, e\}$; then $g_1^{-1}\bigl(g_1(z_0 + f_{j_0}) - g_1 f_{j_0}\bigr) = z_0$, and the cycle closes simultaneously in $z \in \{x, a, b\}$. For the $4$-cycle, choose $j_2$ realizing $-g_2g_1$ on $j_0$ and $j_3$ realizing $-g_3g_2$ on $j_1$; then
  \[
    (g_3g_2g_1)^{-1}\Bigl(g_3\bigl(g_2(g_1(z_0 + f_{j_0}) + f_{j_1}) - g_2g_1f_{j_0}\bigr) - g_3g_2f_{j_1}\Bigr) = z_0.
  \]
  In (1) the twist $g_1$ ranges freely over $\Lambda$, giving $m$ distinct closures; in (2) the pair $(g_1, g_2)$ ranges freely over $\Lambda^2$ and $g_3$ is then free as well with the last twist determined, giving the stated $m^2$ count once the index pattern $(j_0, j_1)$ is fixed.
\end{proof}

\begin{lemma}[Two-step survival contraction on finite product spaces]
  \label{lem:product-survival}
  Let $S$ be a finite state space, $\{F_w\}_{w \in S}$ nonempty finite choice sets with $|F_w| \le M_{\max}$ ($M_{\max} > 0$), and let $\mathrm{step} \in \prod_{w \in S}(F_w \to S)$ satisfy the \emph{$2$-cycle trap condition}: for every $w \in S$ and $c \in F_w$, writing $v := \mathrm{step}(w,c)$, there exists $c' \in F_v$ with $\mathrm{step}(v, c') = w$. On $\Omega := \prod_{w \in S} F_w$ define $X_0(f) := x_0$, $X_{t+1}(f) := \mathrm{step}(X_t(f), f(X_t(f)))$ and $\Inj_n := \{f : t \mapsto X_t(f)\text{ is injective on }\{0,\dots,n\}\}$. Then $\Prob_\Omega[\Inj_{2K}] \le (1 - 1/M_{\max})^K$ for every $K \in \N$.
\end{lemma}

\begin{proof}
  It suffices to prove $|\Inj_{n+2}| \le (1 - 1/M_{\max})|\Inj_n|$ for every $n$, after which induction on $K$ gives the bound. Partition $\Inj_n$ and $\Inj_{n+2}$ by the injective prefix $y = (y_0, \dots, y_n) \in S^{n+1}$. Fix $y$, let $U := \{y_0,\dots,y_{n-1}\}$ and $u := y_n \notin U$, and factor $\Omega \cong (\prod_{w\in U}F_w)\times(\prod_{w\notin U}F_w)$. The prefix match $(X_0,\dots,X_n) = y$ depends only on the coordinates $a \in \prod_{w\in U}F_w$. Fix such an $a$ and factor out the coordinate $u$. For $c \in F_u$ put $v := \mathrm{step}(u,c) = X_{n+1}(f)$. If $v \in U \cup\{u\}$ then $X_{n+1}(f) \in \{X_0,\dots,X_n\}$ and no continuation survives in $\Inj_{n+2}$, which is at most $(1 - 1/M_{\max})\prod_{w\notin U\cup\{u\}}|F_w|$ since $M_{\max} \ge 1$. Otherwise factor out the coordinate $v$: by the trap condition some $c' \in F_v$ has $\mathrm{step}(v,c') = u = X_n(f)$, violating injectivity at step $n+2$, so at most $|F_v| - 1$ choices survive and the fiber is bounded by
  \[
    \bigl(|F_v| - 1\bigr)\!\!\prod_{w\notin U\cup\{u,v\}}\!\!|F_w| = \Bigl(1 - \frac{1}{|F_v|}\Bigr)\!\!\prod_{w\notin U\cup\{u\}}\!\!|F_w| \le \Bigl(1 - \frac{1}{M_{\max}}\Bigr)\!\!\prod_{w\notin U\cup\{u\}}\!\!|F_w|.
  \]
  Summing over $c \in F_u$, over matching $a$, and over injective prefixes $y$ gives the claim.
\end{proof}

\begin{theorem}[Single-walk survival ceilings]
  \label{thm:survival}
  Let $R$ be injective and nonzero, $K \in \N$, and $x_0 \in S$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item Over uniform random $(\rep, h)$, the probability that $\mathrm{rhoTrail}(h, x_0, 0), \dots, \mathrm{rhoTrail}(h, x_0, 2K)$ are pairwise distinct is at most $\bigl(1 - \frac{1}{mk}\bigr)^K$.
    \item If $R$ is $\Lambda$-invariant, then for \emph{every} deterministic section $\rep$ and uniform $h$, the same survival probability is at most $\bigl(1 - \frac{1}{k}\bigr)^K$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  Apply \Cref{lem:product-survival} twice. For (1) take $F_u := \{x \in \Zr : [x] = u\}\times\mathrm{Fin}\,k$, so $|F_u| = |u|k \le mk =: M_{\max}$, and $\mathrm{step}(u,(x,j)) := [x + R_j]$. Since $-1 \in \Lambda$ we have $-(x + R_j) \in [x+R_j]$, so $c' := (-(x+R_j), j)$ gives $\mathrm{step}([x+R_j], c') = [-x] = u$. For (2) take $F_u := \mathrm{Fin}\,k$, $M_{\max} := k$ and $\mathrm{step}(u, j) := [\rep(u) + R_j]$; with $v := \mathrm{step}(u,j)$, pick $g \in \Lambda$ with $g(\rep(u)+R_j) = \rep(v)$ and $j'$ with $R_{j'} = (-g)R_j$, so $\rep(v) + R_{j'} = g\,\rep(u)$ and $\mathrm{step}(v,j') = u$.
\end{proof}

\begin{remark}
  \label{rem:survival-weak}
  \Cref{thm:survival} is sharp as stated. The frozen Lean statements record the slightly weaker ceilings $\bigl(1 - \frac{1-1/k}{mk}\bigr)^K$ and $\bigl(1 - \frac{1-1/k}{k}\bigr)^K$, which are implied by the bounds above since $1 - 1/k \le 1$; the weaker form was chosen there to keep a single uniform shape across both instantiations. Both forms are vacuous at $k = 1$, as they must be, since a single addend makes the walk deterministic with no choice to lose.
\end{remark}

\section{Bounded Independence from an \texorpdfstring{$O(\log^2 r)$}{O(log2 r)}-Bit Hash Seed}
\label{sec:indep}

\begin{proposition}[Explicit $\F_{2^s}$ embedding and balanced projection]
  \label{prop:gf2}
  For all $s \ge 1$, $b \le s$ and any finite set $S$ with $|S| \le 2^s$, there exist a field $F$ of cardinality $2^s$ as an $\F_2$-algebra, an injection $\iota : S \hookrightarrow F$, a surjective $\F_2$-linear map $\mathcal{L} : F \to \F_2^b$, and a bijection $e : \F_2^b \simeq \mathrm{Fin}(2^b)$ such that every fiber of $\phi := e \circ \mathcal{L}$ has cardinality $2^{s-b}$.
\end{proposition}

\begin{proof}
  Take $F := \mathrm{GaloisField}(2, s)$, so $|F| = 2^s$ and $\dim_{\F_2}F = s$; since $|S| \le 2^s$ an injection $\iota$ exists. An $\F_2$-basis of $F$ gives an isomorphism $\varphi : F \xrightarrow{\sim} \F_2^b \times \F_2^{s-b}$. Set $\mathcal{L}(z) := \varphi(z)_1$ and let $e$ be any bijection $\F_2^b \simeq \mathrm{Fin}(2^b)$. Then $\mathcal{L}$ is surjective, and $z \mapsto \varphi(z)_2$ bijects each fiber $(e\circ\mathcal{L})^{-1}(y)$ onto $\F_2^{s-b}$, of size $2^{s-b}$.
\end{proof}

\begin{theorem}[Exact $q_0$-wise independence for every $q_0 \le t$]
  \label{thm:twise}
  Let $F$ be a finite field, $k \ge 1$, $\iota : S \hookrightarrow F$ injective and $\phi : F \to \mathrm{Fin}\,k$ balanced. Then for every $q_0 \le t$, all distinct $u_0, \dots, u_{q_0-1} \in S$ and all $y_0, \dots, y_{q_0-1} \in \mathrm{Fin}\,k$,
  \[
    \#\bigl\{\mathbf{s} \in F^t : \forall i < q_0,\ \mathrm{polyHash}_{\iota, \phi, \mathbf{s}}(u_i) = y_i\bigr\}\cdot k^{q_0} = |F|^t.
  \]
\end{theorem}

\begin{proof}
  Injectivity of $\iota$ makes the nodes $\iota(u_i)$ distinct, so the $q_0 \times q_0$ Vandermonde matrix $V_{i,j} := \iota(u_i)^j$ is invertible over $F$. Split $\mathbf{s} \in F^t \cong F^{q_0}\times F^{t-q_0}$ into low-degree coefficients $\mathbf{s}^{(1)}$ and high-degree coefficients $\mathbf{s}^{(2)}$, and set $\mathrm{shift}(\mathbf{s}^{(2)})_i := \sum_{j<t-q_0}\mathbf{s}^{(2)}_j\,\iota(u_i)^{q_0+j}$. The map $\mathbf{s}\mapsto(V\mathbf{s}^{(1)} + \mathrm{shift}(\mathbf{s}^{(2)}),\,\mathbf{s}^{(2)})$ is a bijection $F^t \xrightarrow{\sim} F^{q_0}\times F^{t-q_0}$ whose first coordinate is the vector of evaluations $\sum_{j<t}\mathbf{s}_j\iota(u_i)^j$. Hence the consistent seed set bijects onto $\bigl(\prod_{i<q_0}\phi^{-1}(y_i)\bigr)\times F^{t-q_0}$, and multiplying its cardinality by $k^{q_0}$ gives $\bigl(\prod_{i<q_0}|\phi^{-1}(y_i)|\cdot k\bigr)|F|^{t-q_0} = |F|^{q_0}|F|^{t-q_0} = |F|^t$.
\end{proof}

\begin{theorem}[Exact $q$-trail trajectory-law equivalence]
  \label{thm:qtrail}
  Let $r$ be prime, $\Lambda \le (\Zr)^\times$, $\rep$ a section, $R : \mathrm{Fin}\,k \to \Zr$ with $k \ge 1$, $F$ a finite field, $\iota : S \hookrightarrow F$ injective, $\phi : F \to \mathrm{Fin}\,k$ balanced, and $q, L, t$ with $q(L-1) \le t$. Then every $q$-tuple of length-$L$ trajectories $\tau : \mathrm{Fin}\,q \times \mathrm{Fin}\,L \to S$---coalescing trajectories included---has the same joint probability under $\mathrm{polyHash}$ with uniform $(\mathbf{s}, x_0) \in F^t \times(\Zr)^q$ as under a full uniform random oracle $h \in (S \to \mathrm{Fin}\,k)$ with uniform $x_0 \in (\Zr)^q$.
\end{theorem}

\begin{proof}
  For $L = 0$ both sides equal $1$. For $L \ge 1$, let $U := \{\tau_i(n) : i < q,\ 0 \le n < L-1\} \subseteq S$ be the set of queried states, so $q_0 := |U| \le q(L-1) \le t$, and for $u \in U$ define the admissible hash set
  \[
    A(u) := \bigl\{j \in \mathrm{Fin}\,k : \forall i < q,\ \forall n < L-1,\ \tau_i(n) = u \implies [\rep(u) + R_j] = \tau_i(n+1)\bigr\}.
  \]
  Induction on $n < L$ shows that $\bigl(\forall i, n,\ \mathrm{rhoTrail}(h, [x_0(i)], n) = \tau_i(n)\bigr)$ holds if and only if $\bigl(\forall i,\ [x_0(i)] = \tau_i(0)\bigr)\wedge\bigl(\forall u \in U,\ h(u) \in A(u)\bigr)$; incompatible coalescing branches give $A(u) = \emptyset$ identically under both models. Since $x_0$ is independent of the hash, both joint probabilities factor as $\Prob_{x_0}[\forall i,\ [x_0(i)] = \tau_i(0)]$ times $\Prob[\forall u \in U,\ h(u) \in A(u)]$. Under $\mathrm{polyHash}$, summing the count of \Cref{thm:twise} at $q_0 \le t$ over $y \in \prod_{u\in U}A(u)$ gives $\prod_{u\in U}|A(u)|/k^{q_0}$; under a full random oracle the probability is $\bigl(\prod_{u\in U}|A(u)|\bigr)k^{N-q_0}/k^N = \prod_{u\in U}|A(u)|/k^{q_0}$.
\end{proof}

The form of \Cref{thm:twise} with $q_0 \le t$---rather than $q_0 = t$---is what \Cref{thm:qtrail} needs, since the queried set $U$ is typically much smaller than $t$ when trails coalesce. The frozen Lean statement records the specialization $q_0 = t$; the general form is the lemma from which it is derived there (\leanref{polyHash\_mwise\_indep\_of\_le}).

\section{Trail Concentration}
\label{sec:concentration}

Throughout this section $r$ is prime, $m = |\Lambda| \ge 2$, $\rep$ is any section, $k \ge 1$, $R : \mathrm{Fin}\,k \to \Zr$ is injective and nonzero, and $\gamma < 1$. We write $T := Q_0 P Q_0$ and $\alpha_r = 1 + (2m-1)/r$.

\begin{lemma}[Kernel mass bounds for distinct nonzero addends]
  \label{lem:row-mass}
  For all $u, v \in S$ and $\ell \ge 1$,
  \[
    P(u, v) \le \frac{m}{k}, \qquad P^\ell(u, v) \le \frac{m}{k}, \qquad P(u, [0]) \le \frac{1}{k}, \qquad \sum_{u \in S} P(u, [0]) \le 1, \qquad P(u, u) \le \frac{m - 1}{k}.
  \]
\end{lemma}

\begin{proof}
  Injectivity of $R$ makes $j \mapsto \rep(u) + R_j$ inject $\{j : [\rep(u)+R_j] = v\}$ into the orbit $v$, of size $|v| \le m$ (and size $1$ for $v = [0]$), giving $P(u,v) \le m/k$ and $P(u,[0]) \le 1/k$. For $\ell = \ell' + 1 \ge 1$, $P^{\ell'+1}(u,v) = \sum_w P^{\ell'}(u,w)P(w,v) \le \frac{m}{k}\sum_w P^{\ell'}(u,w) = m/k$. \Cref{thm:zero-indegree} gives $\sum_u P(u,[0]) \le k/k = 1$. Finally $R_j \neq 0$ gives $\rep(u) + R_j \neq \rep(u)$, so the same injection lands in $u \setminus\{\rep(u)\}$, of size $|u| - 1 \le m-1$.
\end{proof}

\begin{lemma}[Uniform bilinear $L^2(\muorb)$ bounds]
  \label{lem:bilinear-l2}
  Let $\nu_1, \nu_2$ be probability distributions on $S$ with $\chi^2(\nu_i\|\muorb) := \|\nu_i/\muorb - 1\|_{\muorb}^2 \le \varepsilon^2$. Then
  \[
    \sum_{u}\frac{\nu_1(u)\nu_2(u)}{\muorb(u)} \le 1 + \varepsilon^2, \qquad
    \sum_{u}\frac{\nu_1(u)\nu_2(u)}{\sqrt{\muorb(u)}} \le \sqrt{\frac{m}{r}}(1+\varepsilon^2), \qquad
    \sum_{u}\nu_1(u)\nu_2(u) \le \frac{m}{r}(1+\varepsilon^2),
  \]
  and $\|\nu_i\|_{\muorb} \le \frac{m}{r}\sqrt{1+\varepsilon^2}$. Under $\gamma < 1$ these apply to $\nu_t$ for all $t \ge 0$, to $\pi$, and to $\bar\nu_L$ for all $L \ge 1$.
\end{lemma}

\begin{proof}
  Put $h_i := \nu_i/\muorb - 1$, which satisfies $\sum_u \muorb(u)h_i(u) = 0$. Cauchy--Schwarz gives
  \[
    \sum_{u}\frac{\nu_1(u)\nu_2(u)}{\muorb(u)} = \sum_u \muorb(u)(1+h_1(u))(1+h_2(u)) = 1 + \langle h_1, h_2\rangle_{\muorb} \le 1 + \varepsilon^2.
  \]
  Multiplying termwise by $\sqrt{\muorb(u)} \le \sqrt{m/r}$ or $\muorb(u) \le m/r$ gives the next two, and $\|\nu_i\|_{\muorb}^2 = \sum_u\muorb(u)\nu_i(u)^2 \le \frac{m}{r}\sum_u\nu_i(u)^2 \le (m/r)^2(1+\varepsilon^2)$. \Cref{thm:mixing}(3)--(4) give $\chi^2(\nu_t\|\muorb) \le \varepsilon^2$ and $\chi^2(\pi\|\muorb) \le \varepsilon^2$, and the triangle inequality applied to $\bar\nu_L/\muorb - 1 = \frac1L\sum_{t<L}(\nu_t/\muorb - 1)$ gives the same for $\bar\nu_L$.
\end{proof}

\begin{theorem}[Hilbert--Schmidt and trace bounds]
  \label{thm:hs}
  $\|T\|_{\mathrm{HS},\muorb}^2 := \sum_{u,v}\frac{\muorb(u)}{\muorb(v)}T(u,v)^2 \le \alpha_r r/k - 1$, and for every $n \ge 2$,
  \[
    |\tr(T^n)| \le \gamma^{n-2}\,\frac{\alpha_r r}{k}, \qquad \tr(P^n) \le 1 + \gamma^{n-2}\,\frac{\alpha_r r}{k}.
  \]
\end{theorem}

\begin{proof}
  Define the similarity conjugation $\mathcal{B}(K)_{u,v} := \sqrt{\muorb(u)/\muorb(v)}\,K(u,v)$, which satisfies $\mathcal{B}(AB) = \mathcal{B}(A)\mathcal{B}(B)$, $\tr\mathcal{B}(K) = \tr K$ and $\|\mathcal{B}(K)\|_F^2 = \sum_{u,v}\frac{\muorb(u)}{\muorb(v)}K(u,v)^2$. Split over $v \neq [0]$ (where $\muorb(u)/\muorb(v) \le 1$ and $P(u,v) \le m/k$) and $v = [0]$ (where $\muorb(u)/\muorb([0]) \le m$, $P(u,[0]) \le 1/k$ and $\sum_u P(u,[0]) \le 1$, by \Cref{lem:row-mass}):
  \[
    \|\mathcal{B}(P)\|_F^2 \le \sum_{u}\frac{m}{k}\sum_{v}P(u,v) + \frac{m}{k}\sum_u P(u,[0]) \le (N+1)\frac{m}{k} = \frac{\alpha_r r}{k}
  \]
  by \eqref{eq:card-ids}. Since $T(u,v) = (Q_0P)(u,v) = P(u,v) - \nu_1(v)$, expanding $\sum_u \muorb(u)(P(u,v) - \nu_1(v))^2 = \sum_u \muorb(u)P(u,v)^2 - \nu_1(v)^2$, dividing by $\muorb(v)$ and summing over $v$ gives
  \[
    \|\mathcal{B}(T)\|_F^2 = \|\mathcal{B}(P)\|_F^2 - \sum_v \frac{\nu_1(v)^2}{\muorb(v)} \le \frac{\alpha_r r}{k} - 1,
  \]
  because $\sum_v \nu_1(v)^2/\muorb(v) = 1 + \|\nu_1/\muorb - 1\|_{\muorb}^2 \ge 1$. For $x \in \R^S$, setting $f(u) := x(u)/\sqrt{\muorb(u)}$ gives $\|\mathcal{B}(T)x\|_2 = \|Tf\|_{\muorb} \le \gamma\|f\|_{\muorb} = \gamma\|x\|_2$, so columnwise $\|\mathcal{B}(T)^{\ell+1}\|_F \le \gamma^\ell\|\mathcal{B}(T)\|_F$. Writing $n = \ell + 2$ with $\ell \ge 0$, Cauchy--Schwarz gives
  \[
    |\tr(T^n)| = |\tr(\mathcal{B}(T)^{\ell+2})| = \bigl|\langle(\mathcal{B}(T)^{\ell+1})^\top, \mathcal{B}(T)\rangle_F\bigr| \le \gamma^{n-2}\|\mathcal{B}(T)\|_F^2 \le \gamma^{n-2}\frac{\alpha_r r}{k}.
  \]
  Finally $T^n = Q_0P^n = P^n - JP^n$ and $\tr(JP^n) = \sum_u\sum_w \muorb(w)P^n(w,u) = 1$, so $\tr(P^n) = 1 + \tr(T^n)$.
\end{proof}

\begin{proposition}[Trail self-collision]
  \label{prop:selfcoll}
  For every $L \ge 2$, $\sum_{y \text{ non-injective}}\Prob_{\mathrm{MC}}(y) \le \eta_{\mathrm{ub}}(L)$.
\end{proposition}

\begin{proof}
  By backward induction on $L$, $\Prob_{\mathrm{MC}}$ sums to $1$ with exact marginals $\Prob_{\mathrm{MC}}[Y_t = u] = \nu_t(u)$ and $\Prob_{\mathrm{MC}}[Y_{t_1} = u \wedge Y_{t_2} = v] = \nu_{t_1}(u)P^{t_2-t_1}(u,v)$ for $t_1 \le t_2$. A union bound over $0 \le t_1 < t_2 < L$ gives $\Prob_{\mathrm{MC}}[\neg\Inj(Y)] \le \sum_{t_1<t_2}\sum_u \nu_{t_1}(u)P^{t_2-t_1}(u,u)$. Split on the gap $n := t_2 - t_1$. For $n = 1$ there are $L-1$ pairs and \Cref{lem:row-mass} gives $P(u,u) \le (m-1)/k$, contributing $(L-1)(m-1)/k$. For $n \ge 2$ set $d_n := \sum_u \muorb(u)P^n(u,u)$; by \Cref{thm:hs} and $\muorb(u) \le m/r$, $d_n \le \frac{m}{r}\tr(P^n) \le \frac{m}{r} + \alpha_r\frac{m}{k}\gamma^{n-2}$. Splitting $\nu_t = \muorb + (\nu_t - \muorb)$, applying Cauchy--Schwarz with $\|\nu_t/\muorb - 1\|_{\muorb} \le \varepsilon$ (\Cref{thm:mixing}(4)), $P^n(u,u) \le m/k$, and $\sqrt{a+b} \le \sqrt a + \sqrt b$,
  \[
    \sum_{u}\nu_t(u)P^n(u,u) \le d_n + \varepsilon\sqrt{\tfrac{m}{k}d_n} \le \Bigl(\frac{m}{r} + \frac{\varepsilon m}{\sqrt{kr}}\Bigr) + \frac{m}{k}\Bigl(\alpha_r\gamma^{n-2} + \varepsilon\sqrt{\alpha_r}\,(\sqrt\gamma)^{n-2}\Bigr).
  \]
  Re-indexing the pairs with $n \ge 2$ as $t_2 = t_1 + j + 2$ with $0 \le t_1 < L-2$ and $0 \le j < L-2-t_1$, bounding the geometric sums by $(1-\gamma)^{-1}$ and $(1-\sqrt\gamma)^{-1}$, and using $\sum_{t_1=0}^{L-3}(L-2-t_1) = (L-1)(L-2)/2$ gives exactly $\eta_{\mathrm{ub}}(L)$.
\end{proof}

\begin{proposition}[Heavy-set truncation]
  \label{prop:trunc}
  For all $L \ge 1$ and $\delta_{\mathrm{h}} \in (0,1)$, with $B := B(L)$,
  \[
    \sum_{\substack{y \in S^L \\ \exists t < L,\ \bar\nu_L(y_t) > B\muorb(y_t)}}\Prob_{\mathrm{MC}}(y) \le \eta_{\mathrm{h}}(L) \le \delta_{\mathrm{h}}.
  \]
\end{proposition}

\begin{proof}
  Let $S_{\mathrm{heavy}} := \{u : \bar\nu_L(u) > B\muorb(u)\}$, noting $B > 1$. A union bound over $t < L$ gives $\Prob_{\mathrm{MC}}[\exists t < L,\ Y_t \in S_{\mathrm{heavy}}] \le \sum_{t<L}\sum_{u \in S_{\mathrm{heavy}}}\nu_t(u) = L\sum_{u\in S_{\mathrm{heavy}}}\bar\nu_L(u)$. For $u \in S_{\mathrm{heavy}}$ put $x := \bar\nu_L(u)/\muorb(u) - 1 > B - 1 > 0$; the identity $Bx^2 - (B-1)^2(1+x) = (x - (B-1))(Bx + B - 1) > 0$ gives $1 + x \le \frac{B}{(B-1)^2}x^2$, so $\bar\nu_L(u) \le \frac{B}{(B-1)^2}\muorb(u)x^2$. Summing over $u$ and using $\chi^2(\bar\nu_L\|\muorb) \le \varepsilon^2$ (\Cref{lem:bilinear-l2}) gives the bound $LB\varepsilon^2/(B-1)^2 = \eta_{\mathrm{h}}(L)$. If $\varepsilon = 0$ then $\eta_{\mathrm{h}}(L) = 0 \le \delta_{\mathrm{h}}$; if $\varepsilon > 0$ and $B = 1 + u_L + \sqrt{u_L}$ with $u_L = L\varepsilon^2/\delta_{\mathrm{h}}$, then $(B-1)^2 - u_L B = u_L\sqrt{u_L} > 0$, so $\eta_{\mathrm{h}}(L) = \delta_{\mathrm{h}}u_L B/(B-1)^2 \le \delta_{\mathrm{h}}$.
\end{proof}

\begin{theorem}[Bonferroni double-intersection bound]
  \label{thm:bonferroni}
  For all $L \ge 2$, $j_1 \ge 2$, $j_2 \ge 1$ and any predicate $E_{\mathrm{ok}}$ on $S^L$ implying injectivity,
  \begin{multline*}
    \sum_{\substack{y_1, y_2 \in S^L \\ E_{\mathrm{ok}}(y_1)\wedge E_{\mathrm{ok}}(y_2)}}\Prob_{\mathrm{MC}}(y_1)\,\Prob_{\mathrm{MC}}(y_2)\binom{\#\{(t_1,t_2) : y_1(t_1) = y_2(t_2)\}}{2} \\
    \le \frac{L^2}{N}\Bigl(1 + \frac{m-1}{r}\Bigr)(1+\varepsilon^2)\bigl(\dsame{L, j_1} + \drev{L, j_2}\bigr).
  \end{multline*}
\end{theorem}

\begin{proof}
  Write $\mathrm{ordPairs}(L) := \{(t_1,t_2) \in (\mathrm{Fin}\,L)^2 : t_1 < t_2\}$. For injective $y_1, y_2$, any unordered pair of distinct shared hits $\{(a_1,a_2),(b_1,b_2)\}$ has $a_1 \neq b_1$ and $a_2 \neq b_2$, so ordering $a_1 < b_1$ classifies it uniquely as \emph{same-order} ($a_2 < b_2$) or \emph{reverse-order} ($b_2 < a_2$). Dropping $E_{\mathrm{ok}}$ and summing over independent $y_1, y_2$ via the exact two-time marginals bounds the left side by $\sum_{q \in \mathrm{ordPairs}(L)^2}(p_{\mathrm{same}}(q) + p_{\mathrm{rev}}(q))$, where for $q = ((t_1,t_2),(t_1',t_2'))$ with $n_1 := t_2 - t_1 \ge 1$ and $n_2 := t_2' - t_1' \ge 1$,
  \[
    p_{\mathrm{same}}(q) := \sum_{u,v}\nu_{t_1}(u)\nu_{t_1'}(u)P^{n_1}(u,v)P^{n_2}(u,v), \qquad
    p_{\mathrm{rev}}(q) := \sum_{u,v}\nu_{t_1}(u)\nu_{t_1'}(v)P^{n_1}(u,v)P^{n_2}(v,u).
  \]
  We bound the two sums separately, factoring out $\frac{m}{r}L^2(1+\varepsilon^2) = \frac{L^2}{N}(1 + \frac{m-1}{r})(1+\varepsilon^2)$ by \eqref{eq:card-ids}.

  \emph{Same-order.} Split at $n_1 + n_2 \le j_1$ versus $n_1 + n_2 \ge j_1 + 1$. In the first range, \Cref{lem:row-mass} ($P^{n_2}(u,v) \le m/k$) and \Cref{lem:bilinear-l2} give $p_{\mathrm{same}}(q) \le \frac{m}{k}\sum_u\nu_{t_1}(u)\nu_{t_1'}(u) \le \frac{m}{k}\frac{m}{r}(1+\varepsilon^2)$, and there are at most $L^2\binom{j_1}{2}$ such $q$, contributing $\binom{j_1}{2}\frac{m}{k}$. In the second range, splitting $P^n(u,\cdot)/\muorb = \pi/\muorb + (P^n(u,\cdot) - \pi)/\muorb$ and applying \eqref{eq:master-pairing} with $\|(\delta_u - \pi)/\muorb\|_{\muorb} \le \muorb(u)^{-1/2} + \varepsilon$ gives $\|P^n(u,\cdot)/\muorb\|_{\muorb} \le \sqrt{1+\varepsilon^2} + (\muorb(u)^{-1/2}+\varepsilon)\gamma^n \le A_{\max} + \gamma^n/\sqrt{\muorb(u)}$, using $\gamma^n \le \gamma$. Cauchy--Schwarz over $v$ with $\muorb(v) \le m/r$ gives
  \[
    \sum_{v}P^{n_1}(u,v)P^{n_2}(u,v) \le \frac{m}{r}\Bigl(\frac{\gamma^{n_1+n_2}}{\muorb(u)} + A_{\max}\frac{\gamma^{n_1}+\gamma^{n_2}}{\sqrt{\muorb(u)}} + A_{\max}^2\Bigr),
  \]
  and summing over $u$ via \Cref{lem:bilinear-l2} gives $p_{\mathrm{same}}(q) \le \frac{m}{r}(1+\varepsilon^2)\bigl(\gamma^{n_1+n_2} + A_{\max}\sqrt{m/r}(\gamma^{n_1}+\gamma^{n_2}) + A_{\max}^2m/r\bigr)$. Summing over $q$ with $n_1 + n_2 \ge j_1+1$: for each $j \in [j_1+1, 2L]$ there are at most $j-1$ pairs $(n_1,n_2)$ summing to $j$, and telescoping $F(n) := \gamma^{n+1}(n - (n-1)\gamma)$, which satisfies $F(n) - F(n+1) = n\gamma^{n+1}(1-\gamma)^2$, gives $\sum\gamma^{n_1+n_2} \le L^2F(j_1)/(1-\gamma)^2$. Next, $|\mathrm{ordPairs}(L)| \le L^2/2$ and $\sum_{p \in \mathrm{ordPairs}(L)}\gamma^{p_2-p_1} \le L\gamma/(1-\gamma)$ give $\sum(\gamma^{n_1}+\gamma^{n_2}) \le L^3\gamma/(1-\gamma)$; we retain a factor $2$ of slack here, bounding this by $2L^3\gamma/(1-\gamma)$, so that the collected expression is literally $\dsame{L, j_1}$---the sharper constant would halve its third term. Finally $|\mathrm{ordPairs}(L)|^2 \le L^4/4$ handles the last term, and collecting all four gives $\dsame{L, j_1}$.

  \emph{Reverse-order.} Split at $\max(n_1,n_2) \le j_2$ versus $\max(n_1,n_2) \ge j_2+1$. In the first range, bounding $P^{n_2}(v,u) \le m/k$ and collapsing $\sum_u\nu_{t_1}(u)P^{n_1}(u,v) = \nu_{t_1+n_1}(v)$ gives $p_{\mathrm{rev}}(q) \le \frac{m}{k}\frac{m}{r}(1+\varepsilon^2)$; there are at most $L^2j_2^2$ such $q$, contributing $j_2^2m/k$. In the second range assume $n_1 \le n_2$ by symmetry (otherwise swap $(u, t_1, n_1) \leftrightarrow (v, t_1', n_2)$) and split $P^{n_2}(v,u) = \pi(u) + (P^{n_2}(v,u) - \pi(u))$ into $p_{\mathrm{rev}} = I_\pi + I_E$. For $I_\pi$, writing $\sum_v P^{n_1}(u,v)\nu_{t_1'}(v) = \sum_v\pi(v)\nu_{t_1'}(v) + \sum_v(P^{n_1}(u,v)-\pi(v))\nu_{t_1'}(v)$ and applying \eqref{eq:master-pairing} and \Cref{lem:bilinear-l2} ($\|\nu_{t_1'}\|_{\muorb} \le \frac{m}{r}\sqrt{1+\varepsilon^2}$),
  \[
    I_\pi \le \frac{m}{r}(1+\varepsilon^2)\Bigl((1+\varepsilon^2)\frac{m}{r} + f_\varepsilon\sqrt{1+\varepsilon^2}\sqrt{\tfrac{m}{r}}\,\gamma^{n_1}\Bigr).
  \]
  For $I_E$, applying \Cref{thm:mixing}(2) with $\muorb(u) \le m/r$ and $\sqrt{\chi^2} \le \varepsilon$, summing over $u$ first to obtain $\nu_{t_1+n_1}(v)$, and applying \Cref{lem:bilinear-l2} gives $I_E \le \frac{m}{r}(1+\varepsilon^2)f_\varepsilon\gamma^{n_2}$. Summing over $\max(n_1,n_2) \ge j_2+1$: for each $j \in [j_2+1, L]$ there are at most $2j-1$ pairs with $\max(n_1,n_2) = j$, and telescoping $G(n) := \gamma^{n+1}(2n+1 - (2n-1)\gamma)$, which satisfies $G(n) - G(n+1) = (2n+1)\gamma^{n+1}(1-\gamma)^2$, gives $\sum\gamma^{\max(n_1,n_2)} \le L^2G(j_2)/(1-\gamma)^2$; bounding $\gamma^{\min(n_1,n_2)} \le \gamma^{n_1}+\gamma^{n_2}$ and $|\mathrm{ordPairs}(L)|^2 \le L^4/4$ yields $\drev{L, j_2}$.
\end{proof}

\section{Standard-Model Multi-Trail and Distinguished-Point Collisions}
\label{sec:collision}

Three probabilistic tools carry the concentration bounds of \Cref{sec:concentration} to unconditional multi-trail collision bounds: truncated light-set coupling (\Cref{lem:trunc-coupling}), a second-moment engine over $4(L_{\mathrm{tot}}-1)$-wise independent hashes (\Cref{lem:pz-engine}), and Hoeffding's without-replacement concentration inequality (\Cref{lem:hoeffding}).

\begin{lemma}[Truncated light-set transcripts, sequential hitting, and lazy coupling]
  \label{lem:trunc-coupling}
  Fix $B \ge 0$, $L_{\mathrm{tot}} \ge 1$, a prime $r$, subgroup $\Lambda$ of order $m \ge 2$, section $\rep$, and addends $R : \mathrm{Fin}\,k \to \Zr$. Let $h \in (S \to \mathrm{Fin}\,k)$ be a uniform random oracle and $x_0, x_1, \dots \in \Zr$ independent uniform starts. For each trail $i$, define its heavy-stop time
  \[
    \tau_{\mathrm{heavy}}^{(i)} := \min\bigl\{t < L_{\mathrm{tot}} : \bar\nu_{L_{\mathrm{tot}}}\bigl(X_t^{(i)}\bigr) > B\,\muorb\bigl(X_t^{(i)}\bigr)\bigr\}
  \]
  (or $L_{\mathrm{tot}}$ if no such $t$ exists), its truncated transcript $\tau_i := \bigl(\tau_{\mathrm{heavy}}^{(i)},\, t \mapsto \mathbf{1}_{t < \tau_{\mathrm{heavy}}^{(i)}} X_t^{(i)}\bigr)$, and its light visited set $\widetilde{V}_i := \{X_t^{(i)} : t < \tau_{\mathrm{heavy}}^{(i)}\}$ (so $|\widetilde{V}_i| \le L_{\mathrm{tot}}$ and $\bar\nu_{L_{\mathrm{tot}}}(u) \le B m/r$ for all $u \in \widetilde{V}_i$). Set $\beta_{\mathrm{hit}} := B m L_{\mathrm{tot}}^2 / r$. Then:
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item \emph{Support localization.} The event $\tau_i = \tau$ depends solely on $x_i$ and the restriction $h|_{\widetilde{V}(\tau)}$.
    \item \emph{Sequential hitting.} For every $j \ge 1$ and every predicate $Q$ on $j$ truncated transcripts,
      \[
        \Prob\biggl[Q(\tau_0, \dots, \tau_{j-1}) \wedge \widetilde{V}_j \cap \bigcup_{i=0}^{j-1}\widetilde{V}_i \neq \emptyset\biggr]
        \le j\,\beta_{\mathrm{hit}} \cdot \Prob\bigl[Q(\tau_0, \dots, \tau_{j-1})\bigr].
      \]
      In particular, $\Prob[\widetilde{V}_0 \cap \widetilde{V}_1 \neq \emptyset \wedge \widetilde{V}_0 \cap \widetilde{V}_2 \neq \emptyset] \le 2\beta_{\mathrm{hit}}^2$; for any pair predicate $I_{\mathrm{trunc}}$ with $p_2 := \Prob[I_{\mathrm{trunc}}(\tau_0, \tau_1)]$,
      \[
        \Prob\bigl[I_{\mathrm{trunc}}(\tau_0, \tau_1) \wedge I_{\mathrm{trunc}}(\tau_2, \tau_3) \wedge (\widetilde{V}_0 \cup \widetilde{V}_1) \cap (\widetilde{V}_2 \cup \widetilde{V}_3) = \emptyset\bigr] \le p_2^2;
      \]
      and $\Prob[\widetilde{V}_0 \cap \widetilde{V}_1 \neq \emptyset \wedge \widetilde{V}_2 \cap \widetilde{V}_3 \neq \emptyset \wedge (\widetilde{V}_0 \cup \widetilde{V}_1) \cap (\widetilde{V}_2 \cup \widetilde{V}_3) \neq \emptyset] \le 12\beta_{\mathrm{hit}}^3$.
    \item \emph{Lazy two-trail Markov coupling.} Suppose $\mathrm{Good}_{\mathrm{MC}}(y_1, y_2)$ implies that $y_1, y_2 \in S^{L_{\mathrm{tot}}}$ are injective and intersect, and that whenever $\sigma := \min\{t < L_{\mathrm{tot}} : \exists s < L_{\mathrm{tot}},\, y_1(s) = y_2(t)\}$, matching trail $0$ to $y_1$ on $\{0, \dots, L_{\mathrm{tot}} - 1\}$ and trail $1$ to $y_2$ on $\{0, \dots, \sigma\}$ implies a two-trail event $\mathrm{GoodPair}(h, x_0, x_1)$. Then $\Prob_{\mathrm{MC}^2}[\mathrm{Good}_{\mathrm{MC}}] \le \Prob_{h, x_0, x_1}[\mathrm{GoodPair}]$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) Suppose $h_1, h_2$ agree on $\widetilde{V}(\tau)$ and $\tau(h_1, x_i) = \tau$, with stop time $\tau_1$. Induction on $t \le \tau_1$ shows $X_t(h_1, x_i) = X_t(h_2, x_i)$, since every step $t \mapsto t+1$ for $t < \tau_1$ queries $h$ only at $X_t \in \widetilde{V}(\tau)$. This fixes the stopping state $X_{\tau_1}$ as well, so $\tau(h_2, x_i) = \tau$.

  (2) Fix any subset $U \subseteq S$ and factor $(S \to \mathrm{Fin}\,k) \simeq (U \to \mathrm{Fin}\,k) \times (U^c \to \mathrm{Fin}\,k)$, holding $h_U := h|_U$ fixed. A deterministic trajectory that first enters $U$ at step $\sigma < L_{\mathrm{tot}}$ must visit pairwise distinct states $X_0, \dots, X_{\sigma-1} \in U^c$, because any earlier repeat in $U^c$ traps the deterministic walk inside $U^c$ forever. Each valid first-hit prefix $(\sigma, \zeta)$ therefore queries $\sigma$ distinct states in $U^c$ independently of $h_U$, matching the Markov prefix cylinder probability $\muorb(\zeta_0)\prod_{i=0}^{\sigma-1} P(\zeta_i, \zeta_{i+1})$ exactly. Summing over these disjoint prefixes gives
  \[
    \Prob_{h_{U^c}, x_j}\bigl[\exists t < L_{\mathrm{tot}},\, X_t^{(j)} \in U\bigr]
    \le \Prob_{\mathrm{MC}}\bigl[\exists t < L_{\mathrm{tot}},\, Y_t \in U\bigr]
    \le \sum_{t=0}^{L_{\mathrm{tot}}-1}\sum_{u \in U} \nu_t(u) = L_{\mathrm{tot}}\sum_{u \in U}\bar\nu_{L_{\mathrm{tot}}}(u).
  \]
  Conditioning on any realizable tuple $(\tau_0, \dots, \tau_{j-1})$ satisfying $Q$ with $U := \bigcup_{i=0}^{j-1}\widetilde{V}_i$ ($|U| \le j L_{\mathrm{tot}}$ and $\bar\nu_{L_{\mathrm{tot}}}(u) \le B m/r$ on $U$) gives hitting probability at most $L_{\mathrm{tot}} \cdot (j L_{\mathrm{tot}}) \cdot (B m/r) = j\beta_{\mathrm{hit}}$. Applying this sequentially at $j = 2, 1$ yields the triple bound $(2\beta_{\mathrm{hit}})(\beta_{\mathrm{hit}}) = 2\beta_{\mathrm{hit}}^2$. For disjoint $4$-tuples, (1) makes the hash restrictions on $\widetilde{V}_0 \cup \widetilde{V}_1$ and $\widetilde{V}_2 \cup \widetilde{V}_3$ independent, so summing over disjoint pairs $(\tau_0, \tau_1)$ and $(\tau_2, \tau_3)$ gives at most $p_2^2$. For crossing $4$-tuples, either $\widetilde{V}_2$ hits $\widetilde{V}_0 \cup \widetilde{V}_1$ and $\widetilde{V}_3$ hits $\widetilde{V}_0 \cup \widetilde{V}_1 \cup \widetilde{V}_2$, or the symmetric event with $2 \leftrightarrow 3$ holds; applying the bound at $j = 3, 2, 1$ bounds each branch by $6\beta_{\mathrm{hit}}^3$, giving $12\beta_{\mathrm{hit}}^3$.

  (3) Map each $(y_1, y_2) \in \mathrm{Good}_{\mathrm{MC}}$ to the key $\kappa := (y_1, \sigma, \zeta)$, where $\zeta_t = y_2(t)$ for $t \le \sigma$ and $y_2(\sigma)$ for $t > \sigma$. For a given $\kappa$, the match event $\mathrm{Match}_2(\kappa) := (\forall t < L_{\mathrm{tot}},\, X_t^{(0)} = y_1(t)) \wedge (\forall t \le \sigma,\, X_t^{(1)} = \zeta(t))$ queries $W_1 := \{y_1(0), \dots, y_1(L_{\mathrm{tot}}-2)\}$ (of size $L_{\mathrm{tot}}-1$ by injectivity of $y_1$) and $W_2 := \{\zeta(0), \dots, \zeta(\sigma-1)\}$ (of size $\sigma$ by injectivity of $y_2$). By minimality of $\sigma$, $W_1$ and $W_2$ are disjoint, so $\Prob_{h,x_0,x_1}[\mathrm{Match}_2(\kappa)] = \Prob_{\mathrm{MC}}(y_1)\sum_{y_2 : \forall t \le \sigma,\, y_2(t) = \zeta_t}\Prob_{\mathrm{MC}}(y_2)$. The events $\mathrm{Match}_2(\kappa)$ are pairwise disjoint and contained in $\mathrm{GoodPair}$; summing over $\kappa$ yields $\Prob_{\mathrm{MC}^2}[\mathrm{Good}_{\mathrm{MC}}] \le \Prob[\mathrm{GoodPair}]$.
\end{proof}

\begin{lemma}[Truncated Paley--Zygmund engine]
  \label{lem:pz-engine}
  Let $r$ be prime, $|\Lambda| = m \ge 2$, $\rep$ a section, $k \ge 1$, $R : \mathrm{Fin}\,k \to \Zr$, $L_{\mathrm{tot}} \ge 2$, $M \ge 4$, $B \ge 0$, and $F$ a finite field with injective $\iota : S \hookrightarrow F$ and balanced $\phi : F \to \mathrm{Fin}\,k$. Set $t := 4(L_{\mathrm{tot}} - 1)$, and let $I_{\mathrm{trunc}}$ be any predicate on pairs of length-$L_{\mathrm{tot}}$ truncated transcripts implying $\widetilde{V}(\tau_1) \cap \widetilde{V}(\tau_2) \neq \emptyset$. If $p_2 := \Prob_{\mathrm{RO}}[I_{\mathrm{trunc}}(\tau_0, \tau_1)] \ge p_{2,\mathrm{low}} > 0$, then setting $\mu_{\mathrm{low}} := \binom{M}{2} p_{2,\mathrm{low}}$, under $h_{\mathbf{s}} := \mathrm{polyHash}_{\iota,\phi,\mathbf{s}}$ with uniform $(\mathbf{s}, x_0) \in F^t \times (\Zr)^M$:
  \[
    \Prob\bigl[\exists\,\alpha < \beta,\; I_{\mathrm{trunc}}(\tau_\alpha, \tau_\beta)\bigr]
    \ge \mathrm{pzLowerBound}\bigl(\mu_{\mathrm{low}},\, \Etri{L_{\mathrm{tot}}} + \Ecoal{L_{\mathrm{tot}}}\bigr).
  \]
\end{lemma}

\begin{proof}
  Let $Z := \sum_{\alpha < \beta}\mathbf{1}_{I_{\mathrm{trunc}}(\tau_\alpha, \tau_\beta)}$ and $E := \{Z > 0\}$. Every summand in $\E[Z]$ and $\E[Z^2]$ depends on at most $4$ trails of length $L_{\mathrm{tot}}$, and $4(L_{\mathrm{tot}}-1) = t$, so \Cref{thm:qtrail} equates both moments identically to those under a full random oracle $h$. Thus $\mu := \E[Z] = \binom{M}{2}p_2 \ge \mu_{\mathrm{low}} > 0$. Partition $\mathrm{ordPairs}(M)^2 = \mathrm{Diag} \sqcup \mathrm{Shared} \sqcup \mathrm{Disj}$, writing $\beta_{\mathrm{hit}} := B m L_{\mathrm{tot}}^2 / r$:
  \begin{itemize}[leftmargin=*,itemsep=2pt]
    \item \emph{Diagonal ($q_1 = q_2$):} contributes $\binom{M}{2}p_2 = \mu$.
    \item \emph{Shared triples ($q_1 \neq q_2$ sharing one index $u$):} mapping $(q_1, q_2)$ to the ordered triple $(u, v, w)$ of distinct trail indices injects $\mathrm{Shared}$ into distinct triples in $(\mathrm{Fin}\,M)^3$, so $|\mathrm{Shared}| \le M(M-1)(M-2)$. By \Cref{lem:trunc-coupling}(2), each term is at most $2\beta_{\mathrm{hit}}^2$, totaling at most $2M(M-1)(M-2)\beta_{\mathrm{hit}}^2 = \Etri{L_{\mathrm{tot}}}$.
    \item \emph{Disjoint $4$-tuples:} $|\mathrm{Disj}| = \binom{M}{2}\binom{M-2}{2} \le \binom{M}{2}^2$, with $4|\mathrm{Disj}| = M(M-1)(M-2)(M-3)$. By \Cref{lem:trunc-coupling}(2), each contributes at most $p_2^2 + 12\beta_{\mathrm{hit}}^3$, totaling at most $\binom{M}{2}^2 p_2^2 + 3(4|\mathrm{Disj}|)\beta_{\mathrm{hit}}^3 = \mu^2 + \Ecoal{L_{\mathrm{tot}}}$.
  \end{itemize}
  Hence $\E[Z^2] \le \mu + \mu^2 + E_{\mathrm{cov}}$ with $E_{\mathrm{cov}} := \Etri{L_{\mathrm{tot}}} + \Ecoal{L_{\mathrm{tot}}}$. Cauchy--Schwarz gives $\mu^2 = (\E[Z\mathbf{1}_E])^2 \le \Prob[E]\E[Z^2]$, so $\Prob[E] \ge (1 + \mu^{-1} + E_{\mathrm{cov}}\mu^{-2})^{-1} \ge \mathrm{pzLowerBound}(\mu_{\mathrm{low}}, E_{\mathrm{cov}})$.
\end{proof}

\begin{lemma}[Hoeffding without-replacement concentration]
  \label{lem:hoeffding}
  Let $\alpha$ be a finite set of size $N_0 \ge 1$, $1 \le k \le N_0$, and $f : \alpha \to [-1, 1]$ have uniform mean $\mu := \frac{1}{N_0}\sum_{x \in \alpha} f(x)$. Then for every $\lambda \in \R$ and $t \ge 0$, over uniform injective $k$-tuples $R \in \Inj(k, \alpha)$:
  \[
    \E_{R \sim \Inj(k, \alpha)}\!\left[\exp\!\left(\lambda\sum_{j=0}^{k-1}\bigl(f(R_j) - \mu\bigr)\right)\right] \le e^{k\lambda^2/2},
    \qquad
    \Prob_{R \sim \Inj(k, \alpha)}\!\left[\sum_{j=0}^{k-1}\bigl(f(R_j) - \mu\bigr) \ge kt\right] \le e^{-kt^2/2}.
  \]
\end{lemma}

\begin{proof}
  For $p \in [0, 1]$ and $h \in \R$, set $D(x) := 1 - p + p e^x$ and $\psi(x) := \frac{x^2}{8} + px - \ln D(x)$. Then $\psi(0) = 0$, $\psi'(x) = \frac{x}{4} + p - q(x)$ with $q(x) := pe^x/D(x)$ ($\psi'(0) = 0$), and $\psi''(x) = \frac{1}{4} - q(x)(1 - q(x)) = (q(x) - \frac{1}{2})^2 \ge 0$. Hence $\psi(h) \ge 0$, i.e.\ $e^{-ph}(1 - p + pe^h) \le e^{h^2/8}$. Writing $g(x) := f(x) - \mu \in [a, b]$ with $a = -1 - \mu$, $b = 1 - \mu$ ($b - a = 2$), convexity of $\exp$ gives $e^{\lambda g(x)} \le \frac{b - g(x)}{2}e^{\lambda a} + \frac{g(x) - a}{2}e^{\lambda b}$. Averaging over $\alpha$ and setting $p := (1 + \mu)/2 \in [0, 1]$ yields $\frac{1}{N_0}\sum_x e^{\lambda g(x)} \le e^{-p(2\lambda)}(1 - p + pe^{2\lambda}) \le e^{(2\lambda)^2/8} = e^{\lambda^2/2}$.

  Next we verify Hoeffding's without-replacement convexity dominance \cite[Thm.~4]{Hoeffding1963}:
  \[
    \frac{1}{\binom{N_0}{k}}\sum_{A \in \binom{\alpha}{k}}\exp\!\left(\lambda\sum_{a \in A} g(a)\right)
    \le \left(\frac{1}{N_0}\sum_{x \in \alpha} e^{\lambda g(x)}\right)^k.
  \]
  For $A \in \binom{\alpha}{k}$ and $w \in \alpha^k$ with image $D(w) := \{w_0, \dots, w_{k-1}\}$, define the nonnegative transport kernel
  \[
    q(A, w) := \mathbf{1}_{D(w) \subseteq A} \cdot \frac{\binom{N_0}{k}}{N_0^k \binom{N_0 - |D(w)|}{k - |D(w)|}}.
  \]
  Sending $A \mapsto A \setminus D(w)$ bijects $\{A \in \binom{\alpha}{k} : D(w) \subseteq A\}$ onto $\binom{D(w)^c}{k - |D(w)|}$, so $\sum_A q(A, w) = \binom{N_0}{k}/N_0^k$. Any permutation $\sigma \in \mathrm{Perm}(\alpha)$ sending $A_1 \mapsto A_2$ satisfies $q(A_2, \sigma \circ w) = q(A_1, w)$, so $\sum_w q(A, w)$ is independent of $A$; summing over all $\binom{N_0}{k}$ sets $A$ gives $\sum_w q(A, w) = 1$. For $a \in A$, $\mathrm{cnt}(a) := \sum_w q(A, w)\#\{j : w_j = a\}$ is invariant under transpositions of $A$, hence constant on $A$; summing over $a \in A$ gives $\sum_{a \in A}\mathrm{cnt}(a) = k$, so $\mathrm{cnt}(a) = 1$ and $\sum_w q(A, w)\sum_{j=0}^{k-1} g(w_j) = \sum_{a \in A} g(a)$. Jensen's inequality for $\exp$ under the probability weights $q(A, \cdot)$ gives
  \[
    \exp\!\left(\lambda\sum_{a \in A} g(a)\right) \le \sum_{w \in \alpha^k} q(A, w)\exp\!\left(\lambda\sum_{j=0}^{k-1} g(w_j)\right).
  \]
  Summing over $A$ and exchanging sums proves without-replacement dominance. Each $k$-subset $A$ has exactly $k!$ injective orderings, so the uniform expectation over $\Inj(k, \alpha)$ equals that over $\binom{\alpha}{k}$, bounded by $e^{k\lambda^2/2}$. Markov's inequality at $\lambda = t$ yields the tail bound $e^{-kt^2}e^{kt^2/2} = e^{-kt^2/2}$.
\end{proof}

\begin{theorem}[Standard-model multi-trail collision bound]
  \label{thm:basic-rho}
  Let $r$ be prime, $|\Lambda| = m \ge 2$, $\rep$ a section, $k \ge 1$, $R : \mathrm{Fin}\,k \to \Zr$ injective and nonzero with $\gamma < 1$, $L \ge 2$, $M \ge 4$, $\delta_{\mathrm{h}} \in (0, 1)$, and $F$ a finite field with injective $\iota : S \hookrightarrow F$ and balanced $\phi : F \to \mathrm{Fin}\,k$. Set $t := 4(L - 1)$, $B := B(L)$, $\eta := \eta_{\mathrm{ub}}(L)$, $\eta_{\mathrm{h}} := \eta_{\mathrm{h}}(L)$,
  \[
    \rho_{\mathrm{low}} := (1 - \eta - \eta_{\mathrm{h}})^2 - \left(1 + \frac{m-1}{r}\right)(1 + \varepsilon^2)\bigl(\dsame{L, 2} + \drev{L, 2}\bigr),
    \qquad
    \mu_{\mathrm{low}} := \binom{M}{2}\frac{L^2}{N}\rho_{\mathrm{low}}.
  \]
  Whenever $\eta + \eta_{\mathrm{h}} < 1$ and $\rho_{\mathrm{low}} > 0$, over uniform $(\mathbf{s}, x_0) \in F^t \times (\Zr)^M$ with $h_{\mathbf{s}} := \mathrm{polyHash}_{\iota,\phi,\mathbf{s}}$:
  \begin{align*}
    \Prob\bigl[\exists\,\alpha < \beta,\;\exists\,t_1, t_2 < L,\;
      &\mathrm{rhoTrail}(h_{\mathbf{s}}, [x_0(\alpha)], t_1) = \mathrm{rhoTrail}(h_{\mathbf{s}}, [x_0(\beta)], t_2)\bigr] \\
      &\ge \mathrm{pzLowerBound}\bigl(\mu_{\mathrm{low}},\, \Etri{L} + \Ecoal{L}\bigr).
  \end{align*}
\end{theorem}

\begin{proof}
  Let $E_{\mathrm{ok}}(y) := \mathrm{Inj}(y) \wedge \forall i < L,\, \bar\nu_L(y_i) \le B\muorb(y_i)$. By \Cref{prop:selfcoll,prop:trunc}, $\Prob_{\mathrm{MC}}[E_{\mathrm{ok}}] \ge 1 - \eta - \eta_{\mathrm{h}} > 0$. Setting $w_{\mathrm{ok}}(u) := \sum_{i=0}^{L-1}\Prob_{\mathrm{MC}}[E_{\mathrm{ok}}(Y) \wedge Y_i = u]$, we have $\sum_{u \in S} w_{\mathrm{ok}}(u) = L\Prob_{\mathrm{MC}}[E_{\mathrm{ok}}] \ge L(1 - \eta - \eta_{\mathrm{h}})$. Cauchy--Schwarz gives for the intersection count $W := \#\{(t_1, t_2) \in (\mathrm{Fin}\,L)^2 : Y_{t_1}^{(1)} = Y_{t_2}^{(2)}\}$:
  \[
    \E_{\mathrm{MC}^2}\bigl[\mathbf{1}_{E_{\mathrm{ok}}(Y^{(1)}) \wedge E_{\mathrm{ok}}(Y^{(2)})}\,W\bigr]
    = \sum_{u \in S} w_{\mathrm{ok}}(u)^2 \ge \frac{L^2}{N}(1 - \eta - \eta_{\mathrm{h}})^2.
  \]
  Combining this with the pointwise integer inequality $\mathbf{1}_{W \ge 1} \ge W - \binom{W}{2}$ and \Cref{thm:bonferroni} at $j_1 = j_2 = 2$ gives
  \[
    \Prob_{\mathrm{MC}^2}\bigl[E_{\mathrm{ok}}(Y^{(1)}) \wedge E_{\mathrm{ok}}(Y^{(2)}) \wedge W \ge 1\bigr] \ge \frac{L^2}{N}\rho_{\mathrm{low}}.
  \]
  Apply \Cref{lem:trunc-coupling}(3) at $L_{\mathrm{tot}} = L$ with $I_{\mathrm{trunc}}(\tau_0, \tau_1) := (\widetilde{V}_0 \cap \widetilde{V}_1 \neq \emptyset)$: when trail $0$ matches $y_1 \in E_{\mathrm{ok}}$ and trail $1$ matches $y_2 \in E_{\mathrm{ok}}$ up to its first hit $\sigma$, every state along $y_1$ and along $y_2[0..\sigma]$ is $B$-light with respect to $\bar\nu_L$, so the collision belongs to $\widetilde{V}_0 \cap \widetilde{V}_1$. Hence $p_2 \ge \frac{L^2}{N}\rho_{\mathrm{low}}$, and \Cref{lem:pz-engine} at $L_{\mathrm{tot}} = L$ completes the proof.
\end{proof}

\begin{theorem}[Addend concentration at $k = \Theta(m\ln r)$]
  \label{thm:addend}
  Let $\Omega_R := \{R : \mathrm{Fin}\,k \to \Zr \mid R\text{ injective},\; \forall j,\, R_j \neq 0\}$ with $1 \le k \le r - 1$. For every $\tau > 1/(r - 1)$,
  \[
    \Prob_{R \sim \Omega_R}\bigl[\lCay(R) \ge \tau\bigr] \le 2(r - 1)\exp\!\left(-\frac{k(\tau - 1/(r-1))^2}{4}\right).
  \]
  Consequently, for any $\gamma_0$ with $\gamma_0/\sqrt{m} > 1/(r-1)$ and $k \ge 4\ln(2r(r-1))/(\gamma_0/\sqrt{m} - 1/(r-1))^2 = \Theta(m\ln r)$, we have $\Prob_{R \sim \Omega_R}[\gamma < \gamma_0] \ge 1 - 1/r$.
\end{theorem}

\begin{proof}
  Identify $\Omega_R \simeq \Inj(k, \Zr \setminus \{0\})$ ($N_0 = r - 1$). For any $a \neq 0$, $\sum_{x \neq 0}\chi_a(x) = -1$, so $\mathrm{Re}\,\chi_a$ and $\mathrm{Im}\,\chi_a$ have means $-1/(r-1)$ and $0$ on $\Zr \setminus \{0\}$, with range in $[-1, 1]$. Set $\delta := \tau - 1/(r-1) > 0$ and $t := \delta/\sqrt{2}$. If $|\widehat{C}_R(a)| \ge \tau$, then $|\widehat{C}_R(a) + 1/(r-1)| \ge \delta$, so at least one of $\pm(\mathrm{Re}\,\widehat{C}_R(a) + 1/(r-1)) \ge t$ or $\pm\mathrm{Im}\,\widehat{C}_R(a) \ge t$ holds. Applying \Cref{lem:hoeffding} to these four events gives $\Prob[|\widehat{C}_R(a)| \ge \tau] \le 4e^{-kt^2/2} = 4e^{-k\delta^2/4}$. Since $\widehat{C}_R(-a) = \overline{\widehat{C}_R(a)}$, partitioning $\Zr \setminus \{0\} = H \sqcup (-H)$ with $|H| = (r-1)/2$ ($r$ odd) and union-bounding over $H$ yields $\Prob[\lCay(R) \ge \tau] \le \frac{r-1}{2}\cdot 4e^{-k\delta^2/4} = 2(r-1)e^{-k\delta^2/4}$. Setting $\tau = \gamma_0/\sqrt{m}$ gives the corollary.
\end{proof}

\begin{proposition}[Bridging Algorithm~\ref{alg:rho}'s addend sampling to $\Omega_R$]
  \label{prop:addend-law}
  In \Cref{alg:rho}, sampling $k$ distinct nonzero pairs $(c_j, e_j) \in (\Zr)^2 \setminus \{(0,0)\}$ and setting $R_j := c_j + d e_j$ does not produce the exact uniform distribution on $\Omega_R$, because $R_j$ can repeat or equal $0$. However, the total-variation distance between the induced law of $R = (R_0, \dots, R_{k-1})$ and the uniform law on $\Omega_R$ is at most $\bigl(\binom{k}{2} + k\bigr)/r$. At $r \approx 2^{256}$ and $k = 2^{19}$, this gap is at most $2^{-217}$.
\end{proposition}

\begin{proof}
  For any fixed $d \in \Zr$, the linear map $(c, e) \mapsto (c + de, e)$ is a bijection on $(\Zr)^2$ fixing $(0, 0)$, so the pairs $(R_j, e_j)$ are uniformly distributed among injective $k$-tuples in $(\Zr)^2 \setminus \{(0,0)\}$. Conditioned on the event $G_{\mathrm{inj}} := \{R \in \Omega_R\}$, every tuple in $\Omega_R$ has the exact same number $r^k$ of extensions $(e_0, \dots, e_{k-1}) \in (\Zr)^k$ (since $R_j \neq 0$ forces $(R_j, e_j) \neq (0,0)$ and pairwise distinct $R_j$ force pairwise distinct $(R_j, e_j)$), so the conditional law of $R$ given $G_{\mathrm{inj}}$ is \emph{identically} uniform on $\Omega_R$. Hence the total-variation distance equals $\Prob[\neg G_{\mathrm{inj}}]$. By a union bound, for each $j$, $\Prob[R_j = 0] = (r - 1)/(r^2 - 1) = 1/(r + 1) < 1/r$; and for each pair $j_1 < j_2$, $\Prob[R_{j_1} = R_{j_2}] \le (r - 1)/(r^2 - 2) \le 1/r$ (for $r \ge 3$). Summing over $k$ coordinates and $\binom{k}{2}$ pairs yields $\Prob[\neg G_{\mathrm{inj}}] \le (\binom{k}{2} + k)/r$.
\end{proof}

\Cref{prop:addend-law} degrades the combined probability bounds of \Cref{thm:addend,thm:basic-rho,thm:dp-rho} by at most an additive $(\binom{k}{2} + k)/r$. Alternatively, setting $e_j = 0$ for all $j$ (addends in the base subgroup only) makes $R_j = c_j$ directly observable and lets the implementer sample $\Omega_R$ with zero total-variation gap; \Cref{thm:recovery} still holds verbatim because $b_t = \Lambda_t b_0$ varies independently across trails.

\begin{theorem}[Discrete-logarithm recovery across $\Lambda$-twists]
  \label{thm:recovery}
  For every fixed hash $h : S \to \mathrm{Fin}\,k$, section $\rep$, coefficients $c, e : \mathrm{Fin}\,k \to \Zr$, secret $d \in \Zr$, starting values $x_0 : \mathrm{Fin}\,M \to \Zr$, and distinct trail indices $\alpha \neq \beta$, if $\mathrm{rhoTrail}(h, [x_0(\alpha)], t_1) = \mathrm{rhoTrail}(h, [x_0(\beta)], t_2)$ with $R_j = c_j + d e_j$, then over uniform $b_0 : \mathrm{Fin}\,M \to \Zr$ (with $a_0 := x_0 - d b_0$):
  \[
    \Prob_{b_0}\bigl[\mathrm{dlogRecovers}(x_0(\alpha), b_0(\alpha), x_0(\beta), b_0(\beta), t_1, t_2)\bigr] = 1 - \frac{1}{r}.
  \]
\end{theorem}

\begin{proof}
  Holding $x_0$ fixed and setting $a_0 = x_0 - d b_0$ fixes $a_0 + d b_0 = x_0$, so every orbit trajectory $u_t$ and every canonicalizing twist $g_t \in \Lambda$ is completely independent of $b_0$. Define $\Lambda_0 := g_0$, $\Lambda_{t+1} := g_{t+1}\Lambda_t \in \Lambda$, and $\Delta_0 := 0$, $\Delta_{t+1} := g_{t+1}(\Delta_t + e_{h(u_t)})$. Induction on $t$ shows $a_t + d b_t = \rep(u_t)$ and $b_t = \Lambda_t b_0 + \Delta_t$. At a collision $\rep(u_{t_1}^{(\alpha)}) = \rep(u_{t_2}^{(\beta)})$ ($\alpha \neq \beta$), we have $a_{t_1}^{(\alpha)} - a_{t_2}^{(\beta)} = d(b_{t_2}^{(\beta)} - b_{t_1}^{(\alpha)})$, so $\mathrm{dlogRecovers}$ holds if and only if $b_{t_2}^{(\beta)} \neq b_{t_1}^{(\alpha)}$, equivalently
  \[
    b_0(\beta) \neq \Lambda_{\beta, t_2}^{-1}\bigl(\Lambda_{\alpha, t_1} b_0(\alpha) + \Delta_{\alpha, t_1} - \Delta_{\beta, t_2}\bigr).
  \]
  Because $\alpha \neq \beta$, for each assignment to $(b_0(i))_{i \neq \beta}$ exactly $r - 1$ of the $r$ values of $b_0(\beta) \in \Zr$ avoid this single bad value, giving probability $(r - 1)/r = 1 - 1/r$.
\end{proof}

\begin{theorem}[Distinguished-point collision, detection, and storage]
  \label{thm:dp-rho}
  Under the hypotheses of \Cref{thm:basic-rho}, let $A \subseteq F$ satisfy $\theta := |A|/|F| \ge 1/L$. Set $t := 4(2L - 1)$, $B_2 := B(2L)$, $\eta_2 := \eta_{\mathrm{ub}}(2L)$, $\eta_{\mathrm{h},2} := \eta_{\mathrm{h}}(2L)$,
  \[
    \rho_{\mathrm{dp}} := (1 - \eta_2 - \eta_{\mathrm{h}, 2})^2 - 4\left(1 + \frac{m-1}{r}\right)(1 + \varepsilon^2)\bigl(\dsame{2L, 2} + \drev{2L, 2}\bigr),
    \qquad
    \mu_{\mathrm{dp}} := \binom{M}{2}\frac{L^2}{N}\rho_{\mathrm{dp}}.
  \]
  Let $p_{\mathrm{good}}$ be the probability over uniform $(\mathbf{s}, x_0) \in F^t \times (\Zr)^M$ that there exist $\alpha < \beta$ such that trail $\alpha$ is injective and $B_2$-light with respect to $\bar\nu_{2L}$ across all $2L$ steps and collides at some $t_1, t_2 < L$ with trail $\beta$ whose prefix up to $t_2$ is $B_2$-light with respect to $\bar\nu_{2L}$. Let $\mathrm{dpDetected}$ denote existence of $\alpha < \beta$ and $t_1, t_2 < 2L$ with $\mathrm{rhoTrail}_\alpha(t_1) = \mathrm{rhoTrail}_\beta(t_2)$ satisfying $\mathrm{affineDP}_{\iota, A, (\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}})}$ at that orbit. Then:
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item Whenever $\eta_2 + \eta_{\mathrm{h}, 2} < 1$ and $\rho_{\mathrm{dp}} > 0$, $p_{\mathrm{good}} \ge \mathrm{pzLowerBound}\bigl(\mu_{\mathrm{dp}},\, \Etri{2L} + \Ecoal{2L}\bigr)$.
    \item Over uniform $\bigl((\mathbf{s}, x_0), (\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}})\bigr) \in \bigl(F^t \times (\Zr)^M\bigr) \times F^2$, $\Prob[\mathrm{dpDetected}] \ge \frac{1}{2 - 1/L}\,p_{\mathrm{good}}$.
    \item For every fixed $(\mathbf{s}, x_0)$, expected total stored distinguished points across all $M$ trails of length $2L$ over uniform $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}}) \in F^2$ equals $2ML(|A|/|F|)$ identically; when $|A| = \lfloor(|F| + L - 1)/L\rfloor = \lceil|F|/L\rceil$, this is at most $2M(1 + L/|F|)$.
    \item Every detected distinct-trail DP collision with $R_j = c_j + d e_j$ recovers $d$ with probability $1 - 1/r$ over uniform $b_0 \in (\Zr)^M$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  (1) Define the length-$2L$ truncated-pair predicate $I_{\mathrm{dp}}(\tau_1, \tau_2) :\iff (\tau_{1,1} = 2L) \wedge \mathrm{Inj}(\tau_{1,2}) \wedge \exists t_1, t_2 < L,\, t_2 < \tau_{2,1} \wedge \tau_{1,2}(t_1) = \tau_{2,2}(t_2)$, where truncation is taken with threshold $B_2$ against $\bar\nu_{2L}$. This implies $\widetilde{V}(\tau_1) \cap \widetilde{V}(\tau_2) \neq \emptyset$ and matches the good event $\exists\alpha < \beta,\, I_{\mathrm{dp}}(\tau_\alpha, \tau_\beta)$ identically. For two independent length-$2L$ Markov trails $Y^{(1)}, Y^{(2)}$, partition all intersections $W_{\mathrm{all}} = W_1 \sqcup W_2$, where $W_1 := \{(t_1, t_2) \in (\mathrm{Fin}\,L)^2 : Y_{t_1}^{(1)} = Y_{t_2}^{(2)}\}$ and $W_2 := W_{\mathrm{all}} \setminus W_1$. We use the integer inequality
  \begin{equation}
    \label{eq:dp-bonf}
    \mathbf{1}_{w_1 \ge 1 \wedge w_2 = 0} \ge w_1 - \binom{w_1 + w_2}{2} \qquad (\forall w_1, w_2 \in \N).
  \end{equation}
  Indeed, for $w_1 = 0$, $0 \ge -\binom{w_2}{2}$; for $w_1 \in \{1, 2\}$ and $w_2 = 0$, $1 \ge w_1 - \binom{w_1}{2} = 1$; for $w_1 = 1, w_2 \ge 1$, $\binom{1+w_2}{2} \ge 1$; for $w_1 = 2, w_2 \ge 1$, $\binom{2+w_2}{2} \ge 3 > 2$; and for $w_1 \ge 3$, $\binom{w_1+w_2}{2} \ge \binom{w_1}{2} \ge w_1$.

  Let $E_{\mathrm{ok},2}$ be the event that a length-$2L$ trail is injective and $B_2$-light with respect to $\bar\nu_{2L}$ ($\Prob_{\mathrm{MC}}[E_{\mathrm{ok},2}] \ge 1 - \eta_2 - \eta_{\mathrm{h},2}$). Restricting Cauchy--Schwarz to the prefix $t_1, t_2 < L$ gives $\E[\mathbf{1}_{E_{\mathrm{ok},2}^2}|W_1|] \ge \frac{L^2}{N}(1 - \eta_2 - \eta_{\mathrm{h},2})^2$, while \Cref{thm:bonferroni} at length $2L$ and $j_1 = j_2 = 2$ bounds $\E[\mathbf{1}_{E_{\mathrm{ok},2}^2}\binom{|W_{\mathrm{all}}|}{2}]$ by $\frac{(2L)^2}{N}(1 + \frac{m-1}{r})(1 + \varepsilon^2)(\dsame{2L, 2} + \drev{2L, 2})$. Taking expectations of \eqref{eq:dp-bonf} gives
  \[
    \Prob_{\mathrm{MC}^2}\bigl[E_{\mathrm{ok},2}(Y^{(1)}) \wedge E_{\mathrm{ok},2}(Y^{(2)}) \wedge |W_1| \ge 1 \wedge |W_2| = 0\bigr] \ge \frac{L^2}{N}\rho_{\mathrm{dp}}.
  \]
  In \Cref{lem:trunc-coupling}(3) at length $2L$, because $W_2 = \emptyset$, the first hit $\sigma$ of $y_2$ into $y_1$ is forced to satisfy both $s < L$ and $\sigma < L$, witnessing $I_{\mathrm{dp}}(\tau_0, \tau_1)$. Thus $p_2 \ge \frac{L^2}{N}\rho_{\mathrm{dp}}$, and \Cref{lem:pz-engine} at $L_{\mathrm{tot}} = 2L$ proves (1).

  (2) Fix $(\mathbf{s}, x_0)$ in the good event, with trails $\alpha < \beta$ colliding at $t_1, t_2 < L$. By determinism of $\mathrm{rhoStep}$, the merged suffix $w_i := \mathrm{rhoTrail}_\alpha(t_1 + i) = \mathrm{rhoTrail}_\beta(t_2 + i)$ ($0 \le i < L$) consists of $L$ distinct orbits, since trail $\alpha$ is injective on $2L$ steps and $t_1 + i < 2L$. Over uniform $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}}) \in F^2$: for any fixed $u$, $\beta_{\mathrm{dp}} \mapsto \alpha_{\mathrm{dp}}\iota(u) + \beta_{\mathrm{dp}}$ bijects $F$, giving $|F|\cdot|A|$ hits; for any distinct $u \neq v$, $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}}) \mapsto (\alpha_{\mathrm{dp}}\iota(u)+\beta_{\mathrm{dp}},\, \alpha_{\mathrm{dp}}\iota(v)+\beta_{\mathrm{dp}})$ bijects $F^2$ (since $\iota(u) \neq \iota(v)$), giving $|A|^2$ simultaneous hits. Hence $N_{\mathrm{DP}} := \#\{i < L : \alpha_{\mathrm{dp}}\iota(w_i) + \beta_{\mathrm{dp}} \in A\}$ has $\E[N_{\mathrm{DP}}] = L\theta$ and $\E[N_{\mathrm{DP}}^2] = L\theta + L(L-1)\theta^2$. Since $L\theta \ge 1$, the identity $(L\theta)^2(2 - 1/L) - (L\theta + L(L-1)\theta^2) = L\theta(L\theta - 1) \ge 0$ and Paley--Zygmund give
  \[
    \Prob_{\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}}}[N_{\mathrm{DP}} \ge 1]
    \ge \frac{(L\theta)^2}{L\theta + L(L-1)\theta^2}
    \ge \frac{1}{2 - 1/L}.
  \]
  Averaging over $(\mathbf{s}, x_0)$ proves (2).

  (3) For fixed $(\mathbf{s}, x_0)$, exchanging the sum over $(\alpha_{\mathrm{dp}}, \beta_{\mathrm{dp}}) \in F^2$ and $(q, i) \in \mathrm{Fin}\,M \times \mathrm{Fin}(2L)$ with the $1$-wise marginal $|F|\cdot|A|$ gives expected stored DPs equal to $(2ML\cdot|F||A|)/|F|^2 = 2ML(|A|/|F|)$. When $|A| = \lfloor(|F|+L-1)/L\rfloor$, $L|A| \le |F| + L$, yielding $2M(1 + L/|F|)$. Part (4) is \Cref{thm:recovery}.
\end{proof}

\section{Empirical Validation of the Ramp Law and Contraction Slack}
\label{sec:numerics}

Two numerical experiments, reproducible via \code{paper/scripts/run\_experiments.py}, test the two quantitative claims that lie closest to practice: whether the continuum ramp law (\Cref{thm:ramp,cor:p1}) accurately predicts finite-$r$ quotient chains, and how tight the $\sqrt{m}$ factor in \Cref{thm:contraction} actually is.

\paragraph{Experiment A: finite-$r$ validation of the stationary ramp law.}
For $r \in \{2003, 10007\}$ and $m = 2$ ($\Lambda = \{\pm 1\}$) with the minimal-representative section $\rep([x]) = \min(x, r - x)$, we draw $k \in \{16, 32, 64, 128\}$ distinct nonzero addends with each $R_j \in \mathrm{range}(\rep)$ independently with nominal probability $p_{\mathrm{nom}} \in \{0.50, 0.75, 1.00\}$ (recording the realized fraction $p$), construct the exact $N \times N$ transition matrix $P$, compute the stationary distribution $\pi$ by power iteration to residual $< 10^{-14}$, and compare $\pi(u)/\muorb(u)$ against $\rho_p(u) = 1 + (2p - 1)(2u - 1)$ at normalized coordinate $u = 2\rep(\cdot)/(r-1)$. \Cref{fig:ramp} and \Cref{tab:ramp} report the results.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_ramp.pdf}
  \caption{Finite-$r$ validation of the minimal-representative stationary ramp law (\Cref{thm:ramp,cor:p1}). Left: exact stationary density $\pi/\muorb$ of the finite-$r$ quotient kernel ($r = 10007$, $m = 2$, $k = 128$) against the continuum prediction $\rho_p(u) = 1 + (2p-1)(2u-1)$. Right: empirical versus predicted collision factor $\kappa$ and total-variation bias across $(r, k, p)$.}
  \label{fig:ramp}
\end{figure}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$r$ & $k$ & $p$ & $\lCay(R)$ & $\pi([0])$ & fit of $\pi/\muorb$ & $\rho_p(u)$ & $\kappa$ meas. & $\kappa$ pred. & TV meas./pred. \\
\midrule
$2003$ & $16$ & $1.0000$ & $0.645$ & $0$ & $+0.276+1.448u$ & $0.0+2.0u$ & $1.1845$ & $1.3333$ & $0.1860/0.2500$ \\
$2003$ & $64$ & $1.0000$ & $0.636$ & $0$ & $+0.107+1.786u$ & $0.0+2.0u$ & $1.2676$ & $1.3333$ & $0.2248/0.2500$ \\
$10007$ & $32$ & $1.0000$ & $0.685$ & $0$ & $-0.003+2.006u$ & $0.0+2.0u$ & $1.3374$ & $1.3333$ & $0.2556/0.2500$ \\
$10007$ & $128$ & $1.0000$ & $0.635$ & $0$ & $+0.028+1.944u$ & $0.0+2.0u$ & $1.3159$ & $1.3333$ & $0.2440/0.2500$ \\
$10007$ & $128$ & $0.7344$ & $0.288$ & $5.4\mathrm{e}{-}5$ & $+0.555+0.891u$ & $0.5+0.9u$ & $1.0678$ & $1.0732$ & $0.1072/0.1172$ \\
$10007$ & $128$ & $0.4375$ & $0.272$ & $1.1\mathrm{e}{-}4$ & $+1.130-0.259u$ & $1.1-0.2u$ & $1.0069$ & $1.0052$ & $0.0368/0.0312$ \\
$2003$ & $64$ & $0.7031$ & $0.382$ & $3.0\mathrm{e}{-}4$ & $+0.492+1.016u$ & $0.6+0.8u$ & $1.0896$ & $1.0550$ & $0.1358/0.1016$ \\
$2003$ & $64$ & $0.4688$ & $0.317$ & $5.3\mathrm{e}{-}4$ & $+0.965+0.071u$ & $1.1-0.1u$ & $1.0016$ & $1.0013$ & $0.0170/0.0156$ \\
\bottomrule
\end{tabular}

  \caption{Exact stationary statistics of the finite-$r$ minimal-representative quotient kernel ($m = 2$) versus the continuum predictions of \Cref{thm:ramp} evaluated at the realized addend fraction $p$.}
  \label{tab:ramp}
\end{table}

At $r = 10007$ and $p = 1$, the least-squares fit to $\pi/\muorb$ is $-0.003 + 2.006u$ against the predicted $2u$, with empirical $\kappa = 1.3374$ (predicted $1.3333$) and empirical TV bias $0.2556$ (predicted $0.2500$)---within $1\%$ of the continuum law. Whenever $p = 1$, $\pi([0]) = 0$ identically, confirming \Cref{thm:zero-indegree}; as soon as $p < 1$, $\pi([0]) > 0$ and the linear slope tilts to match $2(2p - 1)$.

\paragraph{Experiment B: exact contraction factor $\|Q_0 P Q_0\|_{L^2(\muorb)}$ versus $\lCay(R)$.}
Using the similarity conjugation $\mathcal{B}(T)$ from \Cref{thm:hs}, we compute the exact operator norm $\|Q_0 P Q_0\|_{L^2(\muorb)} = \|\mathcal{B}(T)\|_2$ (largest singular value) and compare it against $\lCay(R)$ and the proved bound $\sqrt{m}\,\lCay(R)$ across $36$ configurations: $r \in \{1009, 2017\}$, $m \in \{2, 3, 6\}$, $k \in \{12, 48\}$, and three addend-pool constructions ($\Lambda$-invariant, canonicalized $R_j \in \mathrm{range}(\rep)$, and full-range). \Cref{fig:gap} and \Cref{tab:gap} summarize the ratios.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\textwidth]{figures/fig2_gap.pdf}
  \caption{Exact quotient contraction norm $\|Q_0 P Q_0\|_{L^2(\muorb)}$ versus $\lCay(R)$ across $36$ configurations ($r \in \{1009, 2017\}$, $m \in \{2, 3, 6\}$, $k \in \{12, 48\}$). For $\Lambda$-invariant pools the ratio is $1.000$ identically; across all $24$ non-reversible configurations the maximum amplification is $1.160$, well below $\sqrt{6} \approx 2.449$.}
  \label{fig:gap}
\end{figure}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{6pt}
  \begin{tabular}{@{}lrrrr@{}}
\toprule
Addend pool & $m$ & \#cfg & $\|Q_0PQ_0\|/\lCay$ & $\|Q_0PQ_0\|/(\sqrt{m}\,\lCay)$ \\
\midrule
$\Lambda$-invariant & $2$ & $4$ & $1.000$--$1.000$ & $0.707$--$0.707$ \\
$\Lambda$-invariant & $3$ & $4$ & $1.000$--$1.000$ & $0.577$--$0.577$ \\
$\Lambda$-invariant & $6$ & $4$ & $1.000$--$1.000$ & $0.408$--$0.408$ \\
\addlinespace[1pt]
canonicalized & $2$ & $4$ & $0.688$--$1.118$ & $0.486$--$0.791$ \\
canonicalized & $3$ & $4$ & $1.025$--$1.160$ & $0.592$--$0.670$ \\
canonicalized & $6$ & $4$ & $0.542$--$0.776$ & $0.221$--$0.317$ \\
\addlinespace[1pt]
full range & $2$ & $4$ & $1.026$--$1.105$ & $0.726$--$0.781$ \\
full range & $3$ & $4$ & $0.805$--$0.945$ & $0.465$--$0.546$ \\
full range & $6$ & $4$ & $0.846$--$1.038$ & $0.345$--$0.424$ \\
\addlinespace[1pt]
\bottomrule
\end{tabular}

  \caption{Range of $\|Q_0 P Q_0\|_{L^2(\muorb)}/\lCay(R)$ and $\|Q_0 P Q_0\|_{L^2(\muorb)}/(\sqrt{m}\,\lCay(R))$ across the $36$ configurations of Experiment~B.}
  \label{tab:gap}
\end{table}

For $\Lambda$-invariant addends the ratio $\|Q_0 P Q_0\|/\lCay(R)$ is $1.000$ to five decimal places in every configuration, matching \Cref{prop:lumpable} and confirming that $\sqrt{m}$ is unattained in the reversible regime. Across all $24$ section-dependent configurations, $\|Q_0 P Q_0\|/\lCay(R)$ never exceeded $1.160$ (and stayed at most $1.038$ at $m = 6$, against the proved bound $\sqrt{6} \approx 2.449$). Because $k_{\min}$ in \Cref{thm:addend} scales as $m/\gamma_0^2$, the entire factor $m$ in $k = \Theta(m\ln r)$ comes from the $\sqrt{m}$ in $\gamma$.

\begin{conjecture}[Dimension-free quotient contraction]
  \label{conj:sqrtm}
  There exists an absolute constant $C$ (independent of $r$, $m$, $k$, $\rep$, and $R$) such that $\|Q_0 P Q_0\|_{L^2(\muorb)} \le C\,\lCay(R)$ for every prime $r$, subgroup $\Lambda$ of order $m \ge 2$, section $\rep$, and addend tuple $R$.
\end{conjecture}

Resolving \Cref{conj:sqrtm} with $C$ close to $1$ would reduce the addend count in \Cref{thm:addend} from $k = \Theta(m\ln r)$ to $k = \Theta(\ln r)$, shrinking $k$ at $r \approx 2^{256}$, $m = 6$ by roughly a factor of $4$ (from $2^{19}$ to $2^{17}$).

\section{Concrete Parameters, Resource Accounting, and Limitations}
\label{sec:concrete}

\Cref{tab:params,tab:resources} evaluate the closed-form bounds of \Cref{thm:basic-rho,thm:dp-rho} via \code{paper/\allowbreak scripts/\allowbreak parameter\_table.py}, setting $L = \lceil\ln r\rceil$, $\gamma_0 = 1/6$, $\delta_{\mathrm{h}} = 0.06$, and $k = 2^{\lceil\log_2 k_{\min}\rceil}$ (where $k_{\min}$ is the threshold of \Cref{thm:addend}). For each row, the trail count $M$ is calibrated by a single dimensionless parameter $\mu_0$ so that the idealized birthday expectation satisfies $\binom{M}{2} L^2 / N \approx \mu_0^2 / 2$, taking $\mu_0 = 4$ in basic mode and $\mu_0 = 5$ in DP mode ($\theta = 1/L$).

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{1.8pt}
  \begin{tabular}{@{}rrlrrrrrrrrrrr@{}}
    \toprule
    Scale $r$ & $m$ & Mode & $k$ & $L$ & $t$ & $M$ & Hash seed & $\rho_{\mathrm{low}}$ & $\mathcal{E}_{\mathrm{triple}}$ & $\mathcal{E}_{\mathrm{coal}}$ & $E_{\mathrm{cov}}$ & $\mathrm{PZ}_{\mathrm{lb}}$ & Rec.\ LB \\
    \midrule
    $10^9\,^\dagger$    & $2$ & Basic & $16{,}384$  & $21$  & $80$    & $4.26\times 10^3$  & $0.28$\,KB  & $0.8530$ & $1.36\times 10^1$    & $8.16\times 10^{-1}$  & $1.44\times 10^1$    & $0.6866$ & $\mathbf{0.6866}$ \\
    $10^{12}\,^\dagger$ & $2$ & Basic & $16{,}384$  & $28$  & $108$   & $1.01\times 10^5$  & $0.51$\,KB  & $0.8492$ & $9.09\times 10^{-1}$ & $2.89\times 10^{-3}$  & $9.11\times 10^{-1}$ & $0.8569$ & $\mathbf{0.8569}$ \\
    $10^{12}\,^\dagger$ & $6$ & Basic & $65{,}536$  & $28$  & $108$   & $5.83\times 10^4$  & $0.50$\,KB  & $0.8470$ & $3.69\times 10^0$    & $3.11\times 10^{-2}$  & $3.72\times 10^0$    & $0.8139$ & $\mathbf{0.8139}$ \\
    $2^{64}$            & $6$ & Basic & $131{,}072$ & $45$  & $176$   & $1.56\times 10^8$  & $1.33$\,KB  & $0.8467$ & $3.16\times 10^{-3}$ & $1.51\times 10^{-8}$  & $3.16\times 10^{-3}$ & $0.8713$ & $\mathbf{0.8713}$ \\
    $2^{128}$           & $6$ & Basic & $262{,}144$ & $89$  & $352$   & $3.39\times 10^{17}$ & $5.41$\,KB  & $0.8433$ & $5.00\times 10^{-12}$ & $2.04\times 10^{-26}$ & $5.00\times 10^{-12}$ & $0.8709$ & $\mathbf{0.8709}$ \\
    $2^{256}$           & $6$ & Basic & $524{,}288$ & $178$ & $708$   & $3.12\times 10^{36}$ & $21.95$\,KB & $0.8404$ & $1.98\times 10^{-30}$ & $1.67\times 10^{-63}$ & $1.98\times 10^{-30}$ & $0.8705$ & $\mathbf{0.8705}$ \\
    \addlinespace[2pt]
    $2^{64}$            & $6$ & DP    & $131{,}072$ & $45$  & $356$   & $1.95\times 10^8$  & $2.71$\,KB  & $0.7026$ & $3.46\times 10^{-1}$ & $1.55\times 10^{-5}$  & $3.46\times 10^{-1}$ & $0.8942$ & $\mathbf{0.4521}$ \\
    $2^{256}$           & $6$ & DP    & $524{,}288$ & $178$ & $1{,}420$ & $3.90\times 10^{36}$ & $44.09$\,KB & $0.6980$ & $2.32\times 10^{-28}$ & $1.90\times 10^{-60}$ & $2.32\times 10^{-28}$ & $0.8972$ & $\mathbf{0.4499}$ \\
    \bottomrule
  \end{tabular}
  \caption{Probability lower bounds from \Cref{thm:basic-rho,thm:dp-rho} at $L = \lceil\ln r\rceil$, $\gamma_0 = 1/6$, $\delta_{\mathrm{h}} = 0.06$, calibrated at $\mu_0 = 4$ (Basic) and $\mu_0 = 5$ (DP, $\theta = 1/L$). Both variance terms $\mathcal{E}_{\mathrm{triple}}$ and $\mathcal{E}_{\mathrm{coal}}$ and their sum $E_{\mathrm{cov}} = \mathcal{E}_{\mathrm{triple}} + \mathcal{E}_{\mathrm{coal}}$ are shown ($\mathcal{E}_{\mathrm{triple}}$ dominates by many orders of magnitude). Rows marked $^\dagger$ are finite-$r$ non-vacuity witnesses: at $r \le 10^{12}$ addend setup dominates search (\Cref{tab:resources}).}
  \label{tab:params}
\end{table}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}rrlrrrrrr@{}}
    \toprule
    Scale $r$ & $m$ & Mode & $s$ & Addend tbl. & Stored DPs & Search / $\sqrt{r/m}$ & Setup / $\sqrt{r/m}$ & Starts ($\log_2$ bits) \\
    \midrule
    $10^9\,^\dagger$    & $2$ & Basic & $29$  & $0.1$\,MiB  & ---                  & $12.6$ & $3.30\times 10^{1}$  & $18.0$ \\
    $10^{12}\,^\dagger$ & $2$ & Basic & $39$  & $0.2$\,MiB  & ---                  & $12.6$ & $1.39\times 10^{0}$  & $22.9$ \\
    $10^{12}\,^\dagger$ & $6$ & Basic & $38$  & $0.6$\,MiB  & ---                  & $12.6$ & $9.63\times 10^{0}$  & $22.2$ \\
    $2^{64}$            & $6$ & Basic & $62$  & $2.0$\,MiB  & ---                  & $12.5$ & $7.18\times 10^{-3}$ & $34.2$ \\
    $2^{128}$           & $6$ & Basic & $126$ & $8.0$\,MiB  & ---                  & $12.6$ & $6.68\times 10^{-12}$ & $66.2$ \\
    $2^{256}$           & $6$ & Basic & $254$ & $32.0$\,MiB & ---                  & $12.6$ & $1.45\times 10^{-30}$ & $130.2$ \\
    \addlinespace[2pt]
    $2^{64}$            & $6$ & DP    & $62$  & $2.0$\,MiB  & $3.90\times 10^8$    & $20.7$ & $7.18\times 10^{-3}$ & $34.5$ \\
    $2^{256}$           & $6$ & DP    & $254$ & $32.0$\,MiB & $7.80\times 10^{36}$ & $20.8$ & $1.45\times 10^{-30}$ & $130.6$ \\
    \bottomrule
  \end{tabular}
  \caption{Full resource accounting for \Cref{tab:params}. Search ops count both walk additions ($ML$ basic, $2ML$ DP) and $M$ Straus--Shamir trail initializations ($\approx 1.5\lceil\log_2 r\rceil$ group ops each); setup counts $k$ double-scalar multiplications ($\approx 1.5k\lceil\log_2 r\rceil$ ops). Setup drops below search for $r \gtrsim 2^{40}$ and below $1\%$ of search for $r \ge 2^{55}$ ($m = 6$). Random starts report $\log_2(2M\lceil\log_2 r\rceil)$ bits, separate from the $22$--$44$\,KB hash seed.}
  \label{tab:resources}
\end{table}

At the headline $256$-bit parameter ($r \approx 2^{256}$, $m = 6$), \Cref{thm:basic-rho} certifies discrete-logarithm recovery probability at least $0.8705$ at $12.6\sqrt{r/m}$ total group operations ($M \approx 3.12 \times 10^{36}$ trails of length $L = 178$, with $\varepsilon = 0.1826$, $B = 109.83$, $\eta = 0.0047$, $\eta_{\mathrm{h}} = 0.0550$), and \Cref{thm:dp-rho} certifies DP detection and recovery probability at least $0.4499$ at $20.8\sqrt{r/m}$ total group operations.

\paragraph{Limitations and open problems.}
Seven limitations, stated plainly:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \emph{Memory versus BSGS.} Because short trails have length $L = \Theta(\ln r)$, launching $M = \Theta(\sqrt{r/m}/\ln r)$ trails yields expected DP storage $\Theta(\sqrt{r/m}/\ln r) = \widetilde{O}(\sqrt{r/m})$ ($7.8 \times 10^{36}$ entries at $2^{256}$), saving only one logarithmic factor over deterministic automorphism-aware Baby-Step Giant-Step \cite{Shanks71,BernsteinLange2013,GalbraithWangZhang2017}, which achieves $O(\sqrt{r/m})$ group operations with no hash at all. Moreover, at $\theta = 1/L$ on length-$2L$ trails each trail emits $\approx 2$ distinguished points, so the DP predicate provides communication-free collision detection under a $2$-wise independent key rather than memory compression.
  \item \emph{Addend-table constant.} The Hoeffding constant in \Cref{thm:addend} is large ($k/(m\ln r) \in [296, 492]$ at $\gamma_0 = 1/6$, giving $k = 2^{19}$ and a $32$\,MiB addend table at $r \approx 2^{256}$, $m = 6$, versus $k \approx 20$ in practice \cite{Teske2001}). Setup cost exceeds search cost on the small-$r$ witness rows ($r \le 10^{12}$), crossing below search near $r \approx 2^{40}$ and below $1\%$ of search at $r \ge 2^{55}$.
  \item \emph{Per-step field arithmetic.} Evaluating the degree-$(t-1)$ polynomial hash over $\F_{2^s}$ by Horner's rule adds $t - 1$ finite-field multiplications per step ($707$ basic, $1{,}419$ DP at $256$-bit scale) alongside each elliptic-curve addition---roughly two orders of magnitude of wall-clock overhead per group operation.
  \item \emph{Total randomness versus hash seed.} Only the partition hash uses an $O(\log^2 r)$-bit seed ($22$--$44$\,KB). The full algorithm additionally uses a $32$\,MiB addend table and $\approx 2^{130}$ random bits for the $M$ starting pairs $(a_0, b_0)$, as discussed in \Cref{sec:intro}.
  \item \emph{Eliminating $\sqrt{m}$ (\Cref{conj:sqrtm}).} Proving $\|Q_0 P Q_0\|_{L^2(\muorb)} \le C\lCay(R)$ with an absolute constant $C$ would tighten $k = \Theta(m\ln r)$ to $k = \Theta(\ln r)$.
  \item \emph{Constant $k = O(1)$ and zero-seed public hashes.} Establishing an $r$-independent spectral gap for constant $k = O(1)$ lies provably beyond $\lCay(R)$ (Dirichlet's pigeonhole principle forces $\lCay(R) \ge 1 - O(r^{-2/k})$) and beyond Chung--Diaconis--Graham convolution \cite{ChungDiaconisGraham1987} because state-dependent $\Lambda$-twists break linear unrolling; it likely requires sum-product methods \cite{BourgainGamburd08}. Likewise, proving $O(\sqrt{r/m})$ collision for a single fixed zero-seed public hash (such as $h(u) = \rep(u) \bmod k$) remains open even on plain $\Zr$.
  \item \emph{Group model and lookahead.} Our theorems model the prime-order subgroup as $(\Zr, +)$ rather than Weierstrass curve coordinates; quantitative finite-$r$ convergence rates from discrete minimal-representative chains to $K_p$ and single-walk survival under $L_0 \ge 2$ lookahead remain open.
\end{enumerate}

\section{Mechanized Verification in Lean 4}
\label{sec:verification}

All mathematical results in \Cref{sec:spectral,sec:ramp,sec:obstructions,sec:indep,sec:concentration,sec:collision} (apart from the two-line TV bridge \Cref{prop:addend-law}, the asymptotic birthday interpretation in \Cref{cor:p1}, and the numerical experiments of \Cref{sec:numerics,sec:concrete}) are mechanized in Lean~4 (\code{v4.35.0} + Mathlib) across $21$ proof and export modules totaling $13{,}706$ lines of code. A separate $286$-line statement-only specification file \code{Challenge.lean} imports only Mathlib and lists the nine bundled theorem signatures with \code{sorry} placeholders (with \code{warn.sorry = false} scoped solely to the \code{Challenge} library in \code{lakefile.toml}) so that the formal statements can be read and compared independently of their proofs. The twenty proof modules in \code{QuotientRhoMixing/} and the export module \code{Solution.lean} contain zero \code{sorry}, zero \code{admit}, zero custom axioms, and zero \code{native\_decide}; all nine proved statements are byte-identical to those in \code{Challenge.lean}. \Cref{tab:lean-map} maps the theorems and propositions of this paper many-to-one onto the nine Lean declarations.

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \renewcommand{\arraystretch}{1.08}
  \begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{5.5cm} @{}}
    \toprule
    Paper results & Lean declaration (\leanref{QuotientRhoMixing.*}) & Proof modules \\
    \midrule
    \Cref{thm:op-factorization,prop:col-defect,prop:power-identity} & \leanref{quotient\_operator\_identities} & \leanmod{M1/\{Operators, OrbL2\}} \\
    \Cref{thm:contraction,prop:doubling} & \leanref{universal\_section\_quotient\_\allowbreak contraction} & \leanmod{M1/\{Fourier, Operators, OrbL2\}} \\
    \Cref{thm:mixing} & \leanref{quotient\_mixing\_and\_stationary\_\allowbreak chi2} & \leanmod{M1/\{Operators, OrbL2\}} \\
    \Cref{thm:ramp,thm:zero-indegree} & \leanref{min\_rep\_continuum\_ramp\_and\_\allowbreak zero\_indegree} & \leanmod{M2/ContinuumRamp} \\
    \Cref{thm:fruitless,prop:lumpable,prop:traps,thm:survival} & \leanref{obstruction\_fruitless\_cycles\_\allowbreak and\_m3\_trap} & \leanmod{M2/\{Obstructions, Survival\}} \\
    \Cref{prop:gf2,thm:twise,thm:qtrail} & \leanref{gf2\_poly\_twise\_indep\_and\_\allowbreak qtrail\_equiv} & \leanmod{M3/PolyHash} \\
    \Cref{thm:hs,prop:selfcoll,prop:trunc,thm:bonferroni} & \leanref{trail\_survival\_truncation\_\allowbreak and\_bonferroni} & \leanmod{M3/\{MarkovTrails, TraceAndTruncation, Bonferroni\}} \\
    \Cref{thm:basic-rho,thm:addend,thm:recovery} & \leanref{standard\_model\_multitrail\_\allowbreak quotient\_rho} & \leanmod{M4/\{PaleyZygmundEngine, TruncatedCoupling, Hoeffding, DlogRecovery\}} \\
    \Cref{thm:dp-rho} & \leanref{standard\_model\_dp\_quotient\_rho} & \leanmod{M4/\{PaleyZygmundEngine, DistinguishedPoints, DlogRecovery\}} \\
    \bottomrule
  \end{tabular}
  \caption{Many-to-one mapping between the paper's theorems and propositions and the nine machine-checked declarations in \code{Challenge.lean} / \code{Solution.lean}.}
  \label{tab:lean-map}
\end{table}

\paragraph{Trust base and artifact availability.}
Running \code{lake build -{}-wfail} compiles all modules with zero errors and zero warnings (with \code{warn.sorry = false} restricted to \code{Challenge.lean}). Running \code{\#print axioms} across all nine exported theorems reports strictly Lean's three standard axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), and all nine theorems pass independent multi-kernel type-checking against \code{Challenge.lean} via \code{lake comparator} (\code{lean}, \code{leanchecker -{}-paranoid}, \code{lean4lean}, \code{nanoda}, \code{con-leche}, and \code{con-ron}; local runs used \code{-{}-inadvisably-no-sandbox}, so a skeptical evaluator should rerun with sandboxing enabled).
\ifanonymous
  Code and reproducible numerical scripts will be linked upon de-anonymization.
\else
  The Lean~4 formalization and the Python scripts reproducing \Cref{sec:numerics,sec:concrete} are archived at \url{https://github.com/sorukumar/quotient-rho-mixing-lean}.
\fi

\section*{Use of AI tools}
The author formulated the problem, designed the quotient-native spectral and multi-trail architecture, reviewed all formal specifications and mathematical claims, and takes full responsibility for the content of the paper. AI coding and theorem-proving agents (Gemini and Claude) played a substantial role under author supervision in drafting Lean~4 proofs, running numerical checks, and revising the manuscript. Every formal theorem is mechanically verified by Lean's kernel, independently of how its proof was produced.

\bibliographystyle{alpha}
\bibliography{references}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{KMPT10}

\bibitem[AR94]{AlonRoichman1994}
Noga Alon and Yuval Roichman.
\newblock Random {C}ayley graphs and expanders.
\newblock {\em Random Structures \& Algorithms}, 5(2):271--284, 1994.

\bibitem[BBB{\etalchar{+}}09]{BaileyBB+09}
Daniel~V. Bailey, Lejla Batina, Daniel~J. Bernstein, Peter Birkner, Joppe~W.
  Bos, Hsieh-Chung Chen, Chen-Mou Cheng, Gauthier Van~Damme, Giacomo
  de~Meulenaer, Luis~J. Dominguez~Perez, Junfeng Fan, Tim G{\"{u}}neysu,
  Frank~K. G{\"{u}}rkaynak, Thorsten Kleinjung, Tanja Lange, Nele Mentens,
  Ruben Niederhagen, Christof Paar, Francesco Regazzoni, Peter Schwabe, Leif
  Uhsadel, Anthony Van~Herrewege, and Bo-Yin Yang.
\newblock Breaking {ECC2K-130}.
\newblock IACR Cryptology ePrint Archive 2009/541, 2009.

\bibitem[BBB{\etalchar{+}}21]{Barbosa2021SoK}
Manuel Barbosa, Gilles Barthe, Karthik Bhargavan, Bruno Blanchet, Cas Cremers,
  Kevin Liao, and Bryan Parno.
\newblock {SoK}: Computer-aided cryptography.
\newblock In {\em 2021 IEEE Symposium on Security and Privacy (SP)}, pages
  777--795. IEEE, 2021.

\bibitem[BDJ14]{BosDudeanuJetchev2014}
Joppe~W. Bos, Alina Dudeanu, and Dimitar Jetchev.
\newblock Collision bounds for the additive {P}ollard {R}ho algorithm for
  solving discrete logarithms.
\newblock {\em Journal of Mathematical Cryptology}, 8(1):71--92, 2014.

\bibitem[BG08]{BourgainGamburd08}
Jean Bourgain and Alex Gamburd.
\newblock Uniform expansion bounds for {C}ayley graphs of
  $\mathrm{SL}_2(\mathbb{F}_p)$.
\newblock {\em Annals of Mathematics}, 167(2):625--642, 2008.

\bibitem[BKL10]{BosKleinjungLenstra2010}
Joppe~W. Bos, Thorsten Kleinjung, and Arjen~K. Lenstra.
\newblock On the use of the negation map in the {P}ollard rho method.
\newblock In {\em Algorithmic Number Theory Symposium (ANTS-IX 2010)}, volume
  6197 of {\em Lecture Notes in Computer Science}, pages 66--82. Springer,
  2010.

\bibitem[BL13]{BernsteinLange2013}
Daniel~J. Bernstein and Tanja Lange.
\newblock Two grumpy giants and a baby.
\newblock In {\em Proceedings of the Tenth Algorithmic Number Theory Symposium
  (ANTS X)}, volume~1 of {\em The Open Book Series}, pages 87--111.
  Mathematical Sciences Publishers, 2013.

\bibitem[BLS11]{BernsteinLangeSchwabe11}
Daniel~J. Bernstein, Tanja Lange, and Peter Schwabe.
\newblock On the correct use of the negation map in the {P}ollard rho method.
\newblock In {\em Public Key Cryptography -- PKC 2011}, volume 6571 of {\em
  Lecture Notes in Computer Science}, pages 128--146. Springer, 2011.
\newblock IACR Cryptology ePrint Archive 2011/003.

\bibitem[CDG87]{ChungDiaconisGraham1987}
F.~R.~K. Chung, Persi Diaconis, and R.~L. Graham.
\newblock Random walks arising in random number generation.
\newblock {\em The Annals of Probability}, 15(3):1148--1165, 1987.

\bibitem[CW79]{CarterWegman1979}
J.~Lawrence Carter and Mark~N. Wegman.
\newblock Universal classes of hash functions.
\newblock {\em Journal of Computer and System Sciences}, 18(2):143--154, 1979.

\bibitem[DGM99]{DuursmaGaudryMorain1999}
Iwan Duursma, Pierrick Gaudry, and Fran{\c{c}}ois Morain.
\newblock Speeding up the discrete log computation on curves with
  automorphisms.
\newblock In {\em Advances in Cryptology -- ASIACRYPT '99}, volume 1716 of {\em
  Lecture Notes in Computer Science}, pages 103--121. Springer, 1999.

\bibitem[dMU21]{deMouraUllrich21}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {L}ean 4 theorem prover and programming language.
\newblock In {\em Automated Deduction -- CADE 28}, volume 12699 of {\em Lecture
  Notes in Computer Science}, pages 625--635. Springer, 2021.

\bibitem[Fil91]{Fill91}
James~Allen Fill.
\newblock Eigenvalue bounds on convergence to stationarity for nonreversible
  {M}arkov chains, with an application to the exclusion process.
\newblock {\em The Annals of Applied Probability}, 1(1):62--87, 1991.

\bibitem[GG16]{GalbraithGaudry2016}
Steven~D. Galbraith and Pierrick Gaudry.
\newblock Recent progress on the elliptic curve discrete logarithm problem.
\newblock {\em Designs, Codes and Cryptography}, 78(1):51--72, 2016.

\bibitem[GLV00]{GallantLambertVanstone2000}
Robert~P. Gallant, Robert~J. Lambert, and Scott~A. Vanstone.
\newblock Improving the parallelized {P}ollard lambda search on anomalous
  binary curves.
\newblock {\em Mathematics of Computation}, 69(232):1699--1705, 2000.

\bibitem[GWZ17]{GalbraithWangZhang2017}
Steven~D. Galbraith, Ping Wang, and Fangguo Zhang.
\newblock Computing elliptic curve discrete logarithms with improved baby-step
  giant-step algorithm.
\newblock {\em Advances in Mathematics of Communications}, 11(3):453--469,
  2017.

\bibitem[Hoe63]{Hoeffding1963}
Wassily Hoeffding.
\newblock Probability inequalities for sums of bounded random variables.
\newblock {\em Journal of the American Statistical Association},
  58(301):13--30, 1963.

\bibitem[KM15]{KijimaMontenegro2015}
Shuji Kijima and Ravi Montenegro.
\newblock Collision of random walks and a refined analysis of attacks on the
  discrete logarithm problem.
\newblock In {\em Public-Key Cryptography -- PKC 2015}, volume 9020 of {\em
  Lecture Notes in Computer Science}, pages 127--149. Springer, 2015.

\bibitem[KMPT10]{KMPT2010}
Jeong~Han Kim, Ravi Montenegro, Yuval Peres, and Prasad Tetali.
\newblock A birthday paradox for {M}arkov chains with an optimal bound for
  collision in the {P}ollard {R}ho algorithm for discrete logarithm.
\newblock {\em The Annals of Applied Probability}, 20(2):495--521, 2010.

\bibitem[KMT07]{KimMontenegroTetali2007}
Jeong~Han Kim, Ravi Montenegro, and Prasad Tetali.
\newblock Near optimal bounds for collision in {P}ollard {R}ho for discrete
  log.
\newblock In {\em Proceedings of the 48th Annual IEEE Symposium on Foundations
  of Computer Science (FOCS 2007)}, pages 215--223. IEEE, 2007.

\bibitem[LPW17]{LevinPeresWilmer17}
David~A. Levin, Yuval Peres, and Elizabeth~L. Wilmer.
\newblock {\em Markov Chains and Mixing Times}.
\newblock American Mathematical Society, Providence, RI, 2nd edition, 2017.

\bibitem[{Mat}20]{mathlib20}
{Mathlib Community}.
\newblock The {L}ean mathematical library.
\newblock In {\em Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs (CPP 2020)}, pages 367--381. ACM, 2020.

\bibitem[MV06]{MillerVenkatesan2006}
Stephen~D. Miller and Ramarathnam Venkatesan.
\newblock Spectral analysis of {P}ollard rho collisions.
\newblock In {\em Algorithmic Number Theory (ANTS-VII)}, volume 4076 of {\em
  Lecture Notes in Computer Science}, pages 573--581. Springer, 2006.
\newblock arXiv:math/0603727.

\bibitem[MV09]{MillerVenkatesan2009}
Stephen~D. Miller and Ramarathnam Venkatesan.
\newblock Non-degeneracy of {P}ollard rho collisions.
\newblock {\em International Mathematics Research Notices}, 2009(1):1--10,
  2009.
\newblock arXiv:0808.0469.

\bibitem[Pol78]{Pollard1978}
John~M. Pollard.
\newblock Monte {C}arlo methods for index computation ($\bmod\, p$).
\newblock {\em Mathematics of Computation}, 32(143):918--924, 1978.

\bibitem[Sha71]{Shanks71}
Daniel Shanks.
\newblock Class number, a theory of factorization, and genera.
\newblock In {\em 1969 Number Theory Institute}, volume~20 of {\em Proceedings
  of Symposia in Pure Mathematics}, pages 415--440. American Mathematical
  Society, 1971.

\bibitem[Sho97]{Shoup1997}
Victor Shoup.
\newblock Lower bounds for discrete logarithms and related problems.
\newblock In {\em Advances in Cryptology -- EUROCRYPT '97}, volume 1233 of {\em
  Lecture Notes in Computer Science}, pages 256--266. Springer, 1997.

\bibitem[Str64]{Straus64}
Ernst~G. Straus.
\newblock Addition chains of vectors (problem 5125).
\newblock {\em The American Mathematical Monthly}, 71(7):806--808, 1964.

\bibitem[Tes98]{Teske1998}
Edlyn Teske.
\newblock Speeding up {P}ollard's rho method for computing discrete logarithms.
\newblock In {\em Algorithmic Number Theory Symposium (ANTS-III)}, volume 1423
  of {\em Lecture Notes in Computer Science}, pages 541--554. Springer, 1998.

\bibitem[Tes01]{Teske2001}
Edlyn Teske.
\newblock On random walks for {P}ollard's rho method.
\newblock {\em Mathematics of Computation}, 70(234):809--825, 2001.

\bibitem[vOW99]{vanOorschotWiener1999}
Paul~C. van Oorschot and Michael~J. Wiener.
\newblock Parallel collision search with cryptanalytic applications.
\newblock {\em Journal of Cryptology}, 12(1):1--28, 1999.

\bibitem[WC81]{WegmanCarter1981}
Mark~N. Wegman and J.~Lawrence Carter.
\newblock New hash functions and their use in authentication and set equality.
\newblock {\em Journal of Computer and System Sciences}, 22(3):265--279, 1981.

\bibitem[WZ99]{WienerZuccherato1999}
Michael~J. Wiener and Robert~J. Zuccherato.
\newblock Faster attacks on elliptic curve cryptosystems.
\newblock In {\em Selected Areas in Cryptography (SAC 1998)}, volume 1556 of
  {\em Lecture Notes in Computer Science}, pages 190--200. Springer, 1999.

\bibitem[WZ12a]{WangZhang2012negation}
Ping Wang and Fangguo Zhang.
\newblock Computing elliptic curve discrete logarithms with the negation map.
\newblock {\em Information Sciences}, 195:277--286, 2012.

\bibitem[WZ12b]{WangZhang2012collision}
Ping Wang and Fangguo Zhang.
\newblock An efficient collision detection method for computing discrete
  logarithms with {P}ollard's {R}ho.
\newblock {\em Journal of Applied Mathematics}, 2012:635909:1--635909:15, 2012.

\end{thebibliography}

\end{document}